\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=9mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,fancyhdr,xcolor}
\definecolor{ink}{RGB}{18,48,81}
\definecolor{accent}{RGB}{12,93,102}
\newcommand{\sect}[1]{\section*{\color{ink}#1}}
\newcommand{\sub}[1]{\par\medskip{\color{accent}\sffamily\bfseries #1}\par}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\FP}{\operatorname{FP}}
\newcommand{\supp}{\operatorname{supp}}\newcommand{\T}{T^\gamma_{Q,R,L;\zeta}}
\newcommand{\dd}{\,d}\newcommand{\W}{\mathcal W}

\newcommand{\marksection}[2]{\pdfdest name {#1} xyz\pdfoutline goto name {#1} {#2}\label{#1}}
\newcommand{\jump}[2]{\leavevmode\pdfstartlink attr {/Border [0 0 0]} goto name {#1}{\color{accent}#2}\pdfendlink}
\newcommand{\nav}[2]{\par\noindent\jump{#1}{#2}\dotfill\pageref{#1}\par}
\begin{document}
\marksection{front}{Title and abstract}
{\color{accent}\sffamily\small HARMONIC ANALYSIS \quad / \quad PREPRINT}\par
\vspace{6mm}
{\color{ink}\LARGE\bfseries A point-evaluation obstruction to convergence\\[3pt]
and a finite part for a determinant integral\\[3pt]
on three copies of $SL(2,\C)$\par}

\vspace{3mm}
{\large Atsuo Sadahiro}\par
{\small ORCID 0009-0007-0245-0426 \qquad 21 December 2026}\par
\sub{Abstract}
We study a determinant multiplier applied to a trace-localized four-leg correlation on hyperbolic three-space. The angular Fourier truncation, dual radius and group cutoff tend to infinity independently. For a fixed nonzero real multiplier, a common limit exists exactly when the trace weight vanishes at $(2,2,2)$. For a fixed nonreal multiplier, every admissible weight has a common limit. In the real case we identify a window-dependent term whose subtraction leaves a window-independent finite part for $Q\ge R^{13/20}$ and $L\ge R^{1/2}$, where $Q,R,L$ denote the three cutoffs in the order given above. When the obstruction is present, the upper growth exponent in the dual radius is $1/2$ in this regime. We also show how samples of the explicit term on two geometric grids with distinct offsets detect equality of the directional averages when the reciprocal log spacing $2\pi/h$ exceeds the upper spectral edge.
\sub{Reading guide}
\nav{1}{Integral and conventions}
\nav{2}{Convergence and the finite part}
\nav{7.4}{Detection on geometric grids}
\nav{8}{Guide to the proofs and related work}
\nav{Y}{Proof of the annular estimates}
\nav{supp}{Supplementary results and alternative proofs}
\sub{Classification}
\sub{AI assistance and verification}
OpenAI ChatGPT generated most of the manuscript, mathematical arguments and verification scripts. The scripts use Python, SymPy, mpmath, NumPy and SciPy to check selected identities, scaling exponents and numerical examples. The checks do not constitute a formal proof or independent expert review.
\clearpage\marksection{1}{1 Integral and conventions}
\sect{1 \quad The integral}

Use curvature $-1$ and hyperbolic volume. Choose the Hermitian matrix model with $o=I$ and $g\cdot B=gBg^\dagger$. Take nonnegative, nonzero $w,v_4\in C_c^\infty((0,\infty))$. With $g_j\in SL(2,\C)$ acting by isometries, set
\[
 f_h(t)=\int_0^\infty h(p)\frac{\sin(pt)}{p\sinh t}\dd p,\quad
 D(g)=\int_{\mathbb H^3}f_{v_4}(d(o,x))\prod_{j=1}^3f_w(d(g_jo,x))\dd x .
\]
Use the continuous value at zero. Write $\tau=(\tr g_j)_j$, $\tau_*=(2,2,2)$ and $a_*=a(\tau_*)$. The space $\mathcal A$ consists of complex smooth weights on $\C^3$ supported in $\max_j|\tau_j-2|\le10^{-12}$, with smoothness in six real coordinates.

For each column $(A,B,C)^t$ of $W\in\C^{3\times3}$ put
\[
 X_j=i\begin{pmatrix}-B&A\\-C&B\end{pmatrix},\quad z_j^2=AC-B^2,\quad g_j=\exp X_j .
\]
On $|\Im z_j|<\pi$ for every $j$, use the pullback below, extended by zero elsewhere:
\[
 H_L(W)=a(\tau)D(g)\prod_{j=1}^3
 \rho_j\!\left(\frac{\log(\|g_j\|_F^2/2)}{L}\right)
 \left|\frac{\sinh z_j}{z_j}\right|^2 .
\]
The smooth $\rho_j$ equal one up to 1 and vanish from 2 onwards. The even $\zeta\in C_c^\infty(\R^{18})$ equals one near zero. Let $a_Q$ be the symmetric Fourier sum of $|\cos\theta|^{1/2}$ at frequencies $2k$, $|k|\le Q$. Set $V_Q(u)=|u|^{1/2}a_Q(\arg u)$ and $V_Q(0)=0$. With coefficient Lebesgue measures and fixed $\gamma\in\C\setminus\{0\}$ define
\[
 \T(a)=(2\pi)^{-9}\!\int\zeta(Z/R)V_Q(\gamma\det Z)
 \left[\int e^{i\Re\tr(W^\dagger Z)}H_L(W)\dd W\right]\dd Z .
\]
\clearpage\marksection{2}{2 Statements and the subtraction convention}\sect{2 \quad Statements and the subtraction convention}
Theorems I and II use the annular bounds proved in \jump{Y}{Appendix Y}. \jump{7.4}{Theorem III} concerns the explicit kernel alone. The notation $Q=\infty$ denotes the complete symbol $|\Re u|^{1/2}$ and $L=\infty$ removes the group windows. Put $\W_K(R)=(1+\log R)^{-K}$ for $R\ge1$.
\sub{Theorem I \quad Independent removal of the cutoffs}
For fixed $\gamma\ne0$ and $a\in\mathcal A$,
\[
 \lim_{Q,R,L\to\infty}\T(a)\ \text{exists independently of relative rates}
 \quad\Longleftrightarrow\quad a_*=0\ \text{or}\ \Im\gamma\ne0 .
\]
Whenever it exists, the limit is independent of the fixed admissible windows. For real $\gamma$ the convergence space has complex codimension one.
\sub{Theorem II \quad Finite part}
Fix real $\gamma\ne0$. There is a linear functional $\FP^\gamma$ independent of the admissible windows such that for every $K>0$,
\[
 \T(a)=a_*P_\zeta(R)+\FP^\gamma(a)+O_{a,K}(\W_K(R)),
 \qquad Q\ge R^{13/20},\quad L\ge\sqrt R . \tag{1}
\]
Constants may depend on all fixed data. The supplement gives wider sufficient rates in X. For $a_*=0$ the finite part is the limit in Theorem I.
\sub{Corollary \quad Growth for a single window}
For real $\gamma\ne0$, along any choices $Q(R),L(R)$ satisfying (1) for all large $R$,
\[
 \limsup_{R\to\infty}\frac{\log(1+|\T(a)|)}{\log R}
 =\begin{cases}0,&a_*=0,\\1/2,&a_*\ne0.\end{cases} \tag{2}
\]
See Supplement T for two-sided excursions with real windows. Theorem I does not assert divergence on every path.
\sub{The explicit term in (1)}
Use probability measure $\mu$ on the unit sphere $S^3\subset\C^2$, $\omega=e^{2\pi i/3}$ and $\epsilon=\pm1$. Define
\[
 (\mathcal V_\epsilon(u)^\dagger)_{j,:}=-\frac i3\omega^{\epsilon(j-1)}
 (u_2^2,-2u_1u_2,u_1^2),\quad
 M_\zeta(s)=2\pi^2\sum_\epsilon\int_{S^3}\zeta(s\mathcal V_\epsilon(u))\dd\mu(u).
\]
Here $\mathcal V_\epsilon(u)$ is a matrix direction, distinct from the scalar multiplier $V_Q$. With $K_{ip}$ the modified Bessel function, put
\[
 C(x,z)=4\pi\int_0^\infty\frac{w(p)K_{ip}(x)K_{ip}(z)}{|\Gamma(1+ip)|^2}\dd p,\qquad
 G(t)=\int_0^\infty v_4(p)\frac{\sin(pt)}p\dd p ,
\]
\[
 K_\zeta(v)=\int_0^\infty\frac{db}{b}\int_0^\infty
 M_\zeta(s)s^4 b^{-5}e^{2v} C(s/b^2,se^v)^3\dd s .
\]
\[
 P_\zeta(R)=-C_\gamma\sqrt R(K_\zeta*G)(\log R),\qquad
 C_\gamma=250\,3^{-19/4}(2\pi)^4\sqrt{\pi/2}\,|\gamma|^{1/2}.
\]
\clearpage\marksection{2.1}{2.1 Reduction to annuli}\sect{2.1 \quad Reduction to annuli}
Write $U_R$ for the integral with $Q=L=\infty$ at fixed $R$. Write $A_{Q,S,L}(\varphi;a)$ for the same construction as in Section 1 with dual factor $\varphi(Z/S)$, retaining the indicated cutoffs. In the formula for $P_\varphi$ replace $\zeta$ by $\varphi$. A test family here consists of even smooth functions on a common compact annulus away from zero, with uniform bounds on each required derivative.

\sub{Three sufficient estimates}
Appendix A proves absolute integrability at $L=\infty$ and estimate 1. Appendix Y derives 2 and 3. Constants may depend on the fixed data and test family. All annular estimates are required for every $J>0$.
\begin{enumerate}
\item At fixed radius $T\ge1$ the finite and complete integrals differ by at most $C_J T^{39/2}(Q^{-1/2}+(1+L)^{-J})$.
\item For $a_*=0$ or $\Im\gamma\ne0$, we have
$|A_{Q,S,L}(\varphi;a)|\le C_J\W_J(S)$ uniformly for $1\le Q,L\le\infty$ and $S\ge1$.
\item For real $\gamma\ne0$, we have
\[
 |A_{Q,S,L}(\varphi;a)-a_*P_\varphi(S)|\le C_J\W_J(S)
\]
for $S\ge1$, $Q\ge S^{13/20}$ and $L\ge\sqrt S$, including infinite cutoffs.
\end{enumerate}
Then Theorems I and II and the growth corollary follow. Estimates 1 and 2 suffice for convergence in Theorem I. The first and third give Theorem II and the obstruction in Theorem I.

\sub{How to read the proof}
For the deduction from these estimates, read \jump{4}{Section 4} up to 4.1, then \jump{6}{Section 6.2} and \jump{7}{Section 7}. For a ratio $1\le c\le2$, the difference test $\zeta(Z/c)-\zeta(Z)$ has common annular support and uniform derivatives, including at $c=1$. Differences of two fixed windows are also annular. These are the only test families required for this deduction.

For the analytic estimates, A gives the first. Sections 3--4 assemble the second. Sections 4.1--6.1 assemble the third. The technical arguments are grouped by their role in \jump{8}{Section 8}. The supplement is optional for all three deductions.
\clearpage\marksection{3}{3 Annuli and unrestricted convergence}\sect{3 \quad Annuli and unrestricted convergence}
All annular estimates below are uniform on a fixed positive annulus with bounded smooth seminorms of the necessary finite orders. This includes the family $\zeta(Z/c)-\zeta(Z)$ for $1\le c\le2$.
\sub{Local inputs for both theorems}
Section 8 locates the supporting arguments for the estimates in Section 2.1.
\begin{enumerate}
\item The pullback is integrable with arbitrary logarithmic weights in the group norms. Consequently, for $T\ge1$ the error in replacing $(Q,L)$ by $(\infty,\infty)$ at radius $T$ is at most
\[
 C_J T^{39/2}\{Q^{-1/2}+(1+L)^{-J}\}. \tag{3}
\]
The exponent is the sum of the real dimension and the multiplier degree.
\item Outside the simultaneous position and dual resonance windows the annular contribution is $O_J(\W_J(S))$, uniformly for $Q,L\ge1$ and $|\gamma|=1$. A fixed modulus contributes $|\gamma|^{1/2}$.
\item In each resonance chart let $S=r^2,\ \ell=rb\ge\ell_0,\ m=r/b$. The radial variable $s$ stays in a compact subinterval of $(0,\infty)$. Let $D_0\ge1$ be the dyadic horizontal scale and $u_D=D_0/b^2$. The volume and symbol give $\ell^{-2}m^{39/2}D_0^4$ per $db/b$. After horizontal integration by parts, the integral in the shared point of a common majorant for the mixed derivatives is bounded by
\[
 M_N=\ell^{-2}\W_J(\ell)(1+u_D)^{-N}.
\]
This estimate uses a selected horizontal direction on each patch. The angle factor is kept separate. For $m<1$ the direct volume bound after summing the shells is $O(\W_J(\ell)m^{39/2})$.
\end{enumerate}
\sub{Two sources of decay}
For $m\ge1$ the stationary phase factor is $m^{-13}$. If $a_*=0$, evaluation at the moving critical point costs $O(D_0/\ell)$ and the normalized remainder costs $O(m^{-1})$. Their sum is $m^{-1}(1+u_D)$. The joint angle and radial bound is $O(m^{-3/2})$, uniformly in the truncation and multiplier angle. For a fixed nonreal multiplier the normalized amplitude costs $O(1)$, while the joint bound improves to $O_\gamma(m^{-5/2})$ near the zero of the critical phase. Away from that zero one uses radial, horizontal or nonstationary phase estimates. Appendix G explains these separate estimates. No uniformity as a nonreal multiplier approaches the real axis is required.

\sub{How the angular gain arises}
Write the angular factor as a sum with coefficients $O((1+|k|)^{-3/2})$ and phases $6k\theta-2k\arg\gamma$. On $|k|\le c m$ for sufficiently small $c$, the derivative of the combined phase has size at least a fixed multiple of $m$. Three integrations in $\theta$ suffice. On the remaining modes the absolute coefficient sum is $O(m^{-1/2})$. Integrating first in $s$ bounds the smooth oscillatory integral by a constant times $(1+m|h(\theta)|)^{-2}$, where $h$ is the critical phase. Its angular integral is $O(m^{-1})$ since $|h'|$ is bounded below. For a fixed nonreal multiplier near $\theta=0$, the angle stays away from a cusp. Abel summation then gives $O_\gamma(m^{-3/2})$ for the high modes in place of $O(m^{-1/2})$. These arguments use normalized amplitude bounds through three angular and two radial derivatives.
\clearpage\marksection{4}{4 From the local estimates to the two limits}\sect{4 \quad From the local estimates to the two limits}
On the central angular patch in either convergent case of Section 3, taking $N=9$ gives a shell bound
\[
 C_J\W_J(rb)b^{-8}D_0^4(1+D_0/b^2)^{-8}.
\]
The shell sum without the logarithmic weight is $O(b^8)$ for $b<1$ and $O(1)$ for $1\le b\le r$. Splitting again at $r^{-1/2}$ bounds the small end by $O(r^{-4})$. On the rest $\log\ell\gtrsim\log r$. The direct bound for $m<1$ is summable. For the nonreal case the complementary angular bound is $O_{\gamma,J}(\W_J(\ell)m^{-9/2})$ per $db/b$ for $m\ge1$, also summable with arbitrary logarithmic decay by splitting at $b=r^{-1/2}$. Increasing $J$ gives $O_K(\W_K(S))$ on every annulus, uniformly in $Q,L$. Summing dyadic differences and a last ratio in $[1,2]$ proves convergence for the complete symbol without group windows. The difference of any two dual windows is annular, so the limit is common. For finite parameters take
$T=\min(Q,R,L)^{1/40}$ in (3) with $J=1$ and sum annuli from $T$ to $R$. The low error is $O(\min(Q,R,L)^{-1/80})$. This proves sufficiency in Theorem I.
\sub{4.1 \quad The real multiplier and its cusp}
In the remaining case, the local phase is $\psi=\Re(i\sigma e^{i\theta}\Phi(v))$ with $v\in\C^{13}$ and $\sigma=\pm1$. The holomorphic critical point $v_*$ is independent of $\theta$. Write $h(\theta)=\psi(v_*,\theta)$. At the base point $|h'(0)|=3$, so a uniform positive lower bound holds nearby. For a smooth patch amplitude $A$, $\lambda=ms\ge1$, the local formula is
\[
 \begin{split}
 &\iint e^{i\lambda\psi}|\sin3\theta|^{1/2}A(v,\theta)\dd v\dd\theta\\
 &\quad=-\frac{(2\pi)^{13}\sqrt{3\pi/2}\ e^{i\lambda h(0)}A(v_*,0)}
 {\lambda^{29/2}|h'(0)|^{3/2}|\det_{\C}\Phi''(v_*)|}
 +O(\lambda^{-31/2}\|A\|_{C^{24}}).
 \end{split} \tag{4}
\]
Indeed, the real Hessian has paired eigenvalues and absolute determinant $|\det_{\C}\Phi''|^2$. In Morse coordinates, after removing $e^{i\lambda h(\theta)}$ and $(2\pi/\lambda)^{13}$, the Gaussian multiplier differs from one by at most $|\xi|^2/(2\lambda)$. The integral of $|\xi|^4(1+|\xi|^2)^{-16}$ in 26 dimensions is finite. Thus the normalized remainder is $O(\lambda^{-1})$ in $C^4_\theta$, with the displayed amplitude norm. Off the stationary patch, 18 integrations by parts suffice since $13+4-18=-1$.

Set $y=h(\theta)-h(0)$. The cusp density becomes $|y|^{1/2}$ times a smooth factor with value $\sqrt3|h'(0)|^{-3/2}$. Removing its value times $e^{-|y|}$ on each half-axis gives the coefficient $2\Gamma(3/2)\cos(3\pi/4)=-\sqrt{\pi/2}$. The residual density is $O(|y|^{3/2})$ near zero. Split at $\lambda^{-1}$ and integrate three times outside to get $O(\lambda^{-5/2})$. Applying the same bound with its leading term to the normalized remainder proves (4).
\clearpage\marksection{5}{5 Reassembling the resonant contribution}\sect{5 \quad Reassembling the resonant contribution}
Let $B=1+\log r$. In $r^{-1/24}\le b\le r/B$ take $D_0\le b^2m^{1/3}$. Then $D_0/\ell\lesssim m^{-2/3}$. Write $u=u_D$ and $\chi=\min(1,u^{-8})$. The following absolute shell bounds include the common scale $rb^{-9}D_0^4=mu^4$.
\[
\begin{array}{ll}
\text{Successive replacements} & \text{Bound per shell and per }db/b\\[2pt]
\hline
\text{Stationary and cusp leading terms} & \W_J(\ell)\chi(u^4+{\bf1}_{u>1}u^5)\\
\text{Three legs and smooth densities at base point} & \W_J(\ell)\chi u^5\\
\text{Fourth leg at its leading approximation} & r^{-1}b^{-3}\chi u^4\\
\text{Critical phase by its linear part} & \W_J(\ell)\chi u^6
\end{array}
\]
Each line compares adjacent integrals. The first includes the commutator from moving the evaluation point. In detail, let $\mathcal S A=H_*A(v_*,0)$ denote evaluation with its smooth density. Write $\mathcal L A=-T(cA)$ for the horizontal adjoint without its scale and $\mathcal L_*$ for the corresponding operator with $c$ evaluated at the critical point. With $\mathcal E A=A(v_*,0)$,
\[
 (\mathcal S\mathcal L-\mathcal L_*\mathcal S)A
 =(TH_*)\mathcal E(cA)+H_*(Tv_*)\cdot\mathcal E\nabla_v(cA).
\]
For $u>1$ the eightfold commutator costs $m^{-1}u^{-7}$ before the scale factor. The second and fourth lines use $D_0/\ell=u/m$ and $m(D_0/\ell)^2=u^2/m$. The third uses a first horizontal moment. Appendices H and P detail the replacements. P also gives a wider horizontal range.

All powers $u^p\chi$ with $0<p<8$ sum uniformly on dyadic shells. For the third line the sum gains $b^8$ when $b<1$. Thus the inner error is $O_J(B^{1-J}+r^{-1})$. On the horizontal tail eight integrations give $O_J(B^{-J}m^{-1/3})$ per $db/b$. The remaining small and large $b$ bounds for the original integral are $O_J(r^{-5/8}+B^{1-J})$. Those for the reconstructed kernel are rapidly decreasing at the small end and $O(r^{-4}B^8)$ at the large end.

The horizontal transform at fixed height gives three copies of $Ht\,C(kH,kt)$ with $H=1+|P|^2$, $k=s/(Hb^2)$, $t=Hb^2e^v$. The earlier tail estimate permits removal of the height window after this transform. The two stationary families yield $M_\varphi$ of Section 2. In the separated basis the density factor is 9 and $|\det_{\C}\Phi''|=6/30375$ at the base point. With the two dual signs and fourth-leg factor the coefficient is
\[
 (2\pi)^4\,\frac{9\cdot30375}{6}(3\sqrt3)^{-13/2}
 \frac{\sqrt{\pi/2}}3\cdot4|\gamma|^{1/2}=C_\gamma .
\]
Hence $A_{\infty,S,L}(\varphi;a)=a_*P_\varphi(S)+O_K(\W_K(S))$ for $L\ge\sqrt S$.
\clearpage\marksection{6}{6 Finite angular sums and the finite part}\sect{6 \quad Finite angular sums and the finite part}
\sub{6.1 \quad The endpoint in the angular estimate}
In a resonant patch the angular series has modes $e^{6ik\theta}$ with coefficients $d_k=O((1+|k|)^{-3/2})$. The patches are chosen independently of $k$. For $m\ge1$ remove the angular symbol and let $F$ denote the integral in $v$ multiplied by $(ms/2\pi)^{13}$, retaining the critical exponential. Differentiation four times before stationary phase costs at most $m^4$. With the integrated majorant convention of Appendix J.1, the local estimate is $\|F^{(4)}\|_\infty\lesssim m^4M_{24}$. Extending the angular patch by zero, the fourth primitive of the missing angular symbol modes has squared $L^2$ norm bounded by a constant times $\sum_{k>Q} k^{-11}$. Integration by parts and Cauchy--Schwarz give $O(Q^{-5}m^4M_{24})$.

Restoring the scale and summing $D_0$ gives the bound per $db/b$
\[
 C_J Q^{-5}r^{13/2}\W_J(rb)
 \begin{cases}b^{67/2},&b<1,\\ b^{-13/2},&1\le b\le r.\end{cases}
\]
Indeed, the scale before the shell sum is $\ell^{-4}m^{39/2-13+4}$ times $D_0^4(1+D_0/b^2)^{-24}$. Its shell factor sums to $O(b^{48})$ or $O(b^8)$, respectively. At $Q\ge S^{13/20}$ the prefactor $Q^{-5}r^{13/2}$ is bounded. The range $b<r^{-1/2}$ contributes $O(r^{-67/4})$, and elsewhere the logarithmic weight survives. The small $m$ and exterior bounds complete the estimate
\[
 A_{Q,S,L}(\varphi;a)=a_*P_\varphi(S)+O_K(\W_K(S)),
 \quad Q\ge S^{13/20},\quad L\ge\sqrt S. \tag{5}
\]
\sub{6.2 \quad Summing the corrected differences}
For an original window the kernel is integrable even at $s=0$. Substituting $x=s/b^2$, $z=se^v$ and using $|K_{ip}|\le K_0$ bounds its absolute moment with weight $e^{\delta v}$ by a constant times
\[
 \int_0^{s_{\max}}\!s^{-1/2-\delta}\dd s
 \int_0^\infty\!x^{3/2}K_0(x)^3\dd x
 \int_0^\infty\!z^{1+\delta}K_0(z)^3\dd z,\qquad -2<\delta<1/2.
\]
Thus $P_\zeta(0+)=0$. Writing $\zeta_c(Z)=\zeta(Z/c)$ and rescaling $s,b$ by $c,\sqrt c$ gives $P_{\zeta_c}(R)=P_\zeta(cR)$. By (5) the corrected complete integral changes by $O_J(\W_J(S))$ from $S$ to $cS$, uniformly for $1\le c\le2$. Summation gives a limit with error $O_K(\W_K(R))$ for $J>K+1$. The difference of two windows is annular, proving independence. For finite cutoffs compare at $T=R^{1/64}$ using (3) with $J=4$. The error is $O(R^{-13/640}+R^{-217/128})$. Keep $Q,L$ fixed up to $R$ and sum (5) for both integrals. The main terms cancel. This proves (1), including linearity by passage to the limit.
\clearpage\marksection{7}{7 Detecting the obstruction}\sect{7 \quad Detecting the obstruction}
\sub{7.1 \quad A nonzero annular direction average is detectable}
For an annular difference $\varphi$ put $F=K_\varphi*G$. If $F=0$, then $\widehat K_\varphi$ vanishes on an open interval since $\widehat G(\xi)=\pi v_4(|\xi|)/(i\xi)$ there, using the negative Fourier sign. The kernel transform is analytic in $|\Im\xi|<1$. Indeed, with the substitutions in Section 6, for $|\Re\delta|<1$ we obtain
\[
 \int e^{\delta v}K_\varphi(v)\dd v
 =\tfrac12\int_0^\infty M_\varphi(s)s^{-1/2-\delta}\dd s
 \iint_{(0,\infty)^2}x^{3/2}z^{1+\delta}C(x,z)^3\dd x\dd z .
\]
Here $s$ stays away from zero. The left side vanishes identically by analytic continuation. At $\delta=1/2$ the double integral is the average of
\[
 \left(\int_0^\infty x^{3/2}\prod_{j=1}^3K_{ip_j}(x)\dd x\right)^2
 \quad\text{under}\quad
 \prod_{j=1}^3\frac{4\pi w(p_j)\dd p_j}{|\Gamma(1+ip_j)|^2}.
\]
It is strictly positive. The inner integral is real analytic in the real frequencies by domination with $K_{1/4}$ for $|\Im p_j|<1/4$, and positive at zero. It cannot vanish on the cube of an interval where $w>0$. Hence the entire first factor is zero. On $\delta=1/2+i\xi$ Fourier uniqueness in $\log s$ gives $M_\varphi=0$. The converse follows from the definition.
\sub{7.2 \quad Growth and the necessity in Theorem I}
For nonzero $F$ the function $\widehat F$ is smooth and compactly supported. If $F(t)=O(e^{-dt})$ as $t\to+\infty$ for some $d>0$, the integral defining $\widehat F$ extends holomorphically into $0<\Im z<d$, continuously to the real line. Across an open boundary interval disjoint from the support, extension by zero is holomorphic by Morera's theorem. The identity theorem forces $F=0$, a contradiction.

Fix $c>1$. Then $M_{\zeta_c-\zeta}$ cannot vanish identically. Otherwise $M_\zeta(s)=M_\zeta(s/c)$ would force its small-$s$ value $4\pi^2$ at every scale, contradicting compact support. Thus $P_\zeta(cR)-P_\zeta(R)$ cannot be $O(R^{1/2-d})$ for any $d>0$. The same holds for $P_\zeta(R)$. Section 6 gives all polynomial moments in $v$ for $K_\zeta$, so $P_\zeta(R)=o(\sqrt R\,\W_N(R))$ for each $N>0$. Equation (1) proves (2). For $a_*\ne0$ this rules out a common finite limit. Evaluation at $\tau_*$ maps $\mathcal A$ onto $\C$ by a smooth bump, proving codimension one. This completes Theorem I under the stated local inputs.
\clearpage\marksection{7.4}{7.4 Sampled window detection}\sect{7.4 \quad Sampled window detection}
\sub{Theorem III \quad An unconditional statement for the explicit kernel}
Use the data of Sections 1 and 2 with real $\gamma\ne0$. Let $\varphi$ be an admissible window or a difference of two such windows. Put
\[
 p_-=\min\supp v_4,\qquad p_+=\max\supp v_4,\qquad
 R_n=e^{t_0+nh},\qquad q=2\pi/h>p_+ .
\]
For each offset $t_0$ modulo $h$ define
\[
 E(t_0)=\limsup_{n\to\infty}
 \frac{\log(1+|P_\varphi(R_n)|)}{\log R_n}.
\]
If $M_\varphi=0$ then $P_\varphi=0$. Otherwise $E(t_0)=1/2$ for every offset when $q\ne p_-+p_+$. At $q=p_-+p_+$ the same conclusion holds except possibly for one offset modulo $h$. At any exceptional offset the samples vanish identically. In particular for any two distinct offsets modulo $h$ the larger exponent is $1/2$ exactly when $M_\varphi\ne0$.

No estimate on the original determinant integral enters this assertion. Under Theorem II, for $a_*\ne0$ it applies also to the exponent of the integral or of the corresponding difference at the allowed rates. At an exceptional offset the integral then tends to the finite part, or the difference tends to zero.

\sub{Proof. Spectral support}
Write $f=-C_\gamma K_\varphi*G$. The moment estimate in Section 6.2 makes $\widehat K_\varphi$ analytic in $|\Im\xi|<1/2$. For a difference with nonzero average, Section 7.1 gives $f\ne0$. For a single window use the dilation difference in Section 7.2 and the kernel scaling identity. Thus the analytic factor is nonzero off isolated zeros on the real line. Since $\widehat G(\xi)=\pi v_4(|\xi|)/(i\xi)$ away from zero, $\widehat f$ is smooth and has support exactly $\supp v_4\cup(-\supp v_4)$. In particular there are nonzero values arbitrarily close to either positive endpoint from the interior. No connectedness of the support is assumed.

\clearpage\marksection{7.5}{7.5 Periodization and the exceptional offset}\sect{7.5 \quad Periodization and the exceptional offset}
With the convention $D(\theta)=\sum_{n\in\mathbb Z} f(t_0+nh)e^{-in\theta}$, Fourier inversion gives
\[
 D(hx)=h^{-1}\sum_{j\in\mathbb Z}
 e^{it_0(x+jq)}\widehat f(x+jq).
\]
Indeed the right side is smooth and periodic, and substitution in its Fourier coefficients gives the samples. It vanishes near $x=0$ since $q>p_+$ and $p_->0$. For $0<x<q$ only the terms $j=0,-1$ are possible. Their supports have respective extreme points
\[
 [p_-,p_+]\qquad\text{and}\qquad[q-p_+,q-p_-].
\]
If the left endpoints differ, a nonzero value near the smaller one has no other contribution. This works on either side of $q=p_-+p_+$.

At equality, $D=0$ identically is equivalent to
\[
 \widehat f(x)+e^{-it_0q}\widehat f(x-q)=0\qquad (0<x<q).
\]
Taking an $x$ with $\widehat f(x-q)\ne0$ fixes at most one value of the unit scalar, hence at most one offset modulo $h$. This is a necessary and sufficient test when imposed for the entire interval. No existence of such an offset for this kernel is asserted.

If $D\ne0$, exponential decay of the samples for positive $n$ would extend their bilateral Laurent series to an outer annulus with continuous boundary values by rapid decay. On $z=e^{-i\theta}$ the boundary function is $D$. Extension by zero across the gap and the identity theorem give a contradiction. As $P_\varphi(R_n)=\sqrt{R_n}f(t_0+nh)$, an exponent below $1/2$ would imply precisely this decay. Boundedness of $f$ gives the upper bound. This proves Theorem III.

\sub{Example and scope}
For $p_-=1$, $p_+=3$, a spacing $h=4\pi/7$ gives $q=7/2$. Only the translated negative band reaches a neighborhood to the right of $1/2$, so every offset detects a nonzero profile. At $h=\pi/2$ the two extreme intervals coincide. Taking offsets $0$ and $h/2$ gives opposite phase factors, precluding simultaneous cancellation. This detection criterion needs no reconstruction of the profile.
\clearpage\marksection{8}{8 Scope and proof dependencies}\sect{8 \quad Scope and proof dependencies}
\sub{What the conclusions require}
The point-evaluation criterion uses the annular bound in Section 2.1 for sufficiency. Necessity follows here from the finite part and detection. Supplement S gives a shorter necessity argument using a single annulus.

For two fixed windows, the difference of their main terms is bounded at infinity exactly when their two-family averages agree at every positive scale. Indeed, boundedness would give exponential decay of the annular convolution in log radius. Section 7 rules this out unless the averages agree. If $a_*\ne0$, (1) transfers the same test to the difference of the original integrals in its rate regime. For $a_*=0$ that difference always tends to zero.

The subtraction is normalized by the explicit kernel formula. Adding a common constant $d$ to every main term would change the finite part by $-d\,a_*$. Such a shift violates $P_\zeta(0+)=0$ unless $d=0$. No optimality of the cutoff rates or extension to arbitrary trace support is asserted.
\sub{Technical arguments in proof order}
The letters are stable identifiers shared with the supplement. Select a heading to jump to its first page.
\nav{A}{A, A.1 \quad Absolute integrability and fixed-radius comparison}
\nav{B}{B, O \quad Location of resonance and the trace equations}
\nav{C}{C, D \quad Singular symbol and the two exterior regions}
\nav{J}{J, J.1 and N \quad Partitions, transport and exterior summation}
\nav{E}{E, F and U.3 \quad Hessian, packet bounds and horizontal directions}
\nav{M}{M, M.2 and G \quad Mixed derivatives and angular summation}
\nav{H}{H and P \quad Comparison with the linear model}
\nav{I}{I, I.1 and W.3 \quad Plane transform, directions and height limit}
\nav{R}{R and R.2 \quad Normalization of the leading term}
\nav{Y}{Y \quad Proof of the two annular estimates}
\sub{Verification status}
Y supplies an internal proof in the frame of Section 1. \jump{Z}{Appendix Z} records checks of the coordinate and cutoff conventions. Its analytic estimates have not undergone independent external review. No numerical onset of the asymptotic regime is claimed.
\sub{Independent conclusion}
\jump{7.4}{Theorem III} uses the kernel moments, scaling and Mellin detection from Sections 6.2 and 7.1. These arguments precede the application of the annular estimates and use only the explicit formulas. \jump{8.1}{Section 8.1} compares the scope of the results with earlier work.
\clearpage\marksection{8.1}{8.1 Related problems and scope of the claims}\sect{8.1 \quad Related problems and scope of the claims}
\sub{Hyperbolic kernels and transforms}
Baez and Barrett, \emph{Integrability for Relativistic Spin Networks} (arXiv:gr-qc/0101107), give convergence results for hyperbolic graph evaluations. Sadahiro, \emph{Global equal-weight asymptotics of normalized Lorentzian 10j integrals} (Hexagon 2612.00603v2), studies simultaneous growth of ten labels on a complete graph. Here the packets are fixed and the limiting parameters are the Fourier truncation, dual radius and group cutoff. No large-label theorem is invoked.

Oriti and Rosati, \emph{Non-commutative Fourier transform for the Lorentz group via the Duflo map} (arXiv:1812.08616), develop a group transform. Section 1 specifies an ordinary coefficient-space Fourier pairing after a local pullback. The distinction matters for the dual change of basis in I.1.

\sub{Regularization}
Felder and Kazhdan, \emph{Regularization of divergent integrals} (arXiv:1611.05057), relate the dependence of finite parts to local residues for singular forms. Li, \emph{Generalized zeta integrals on certain real prehomogeneous vector spaces} (arXiv:1912.00809), studies continuation and functional equations with prescribed test spaces. Supplement K explains the comparison at fixed group cutoff. The issue in Theorems I and II is uniform control as the test family and angular truncation vary together.

\sub{Oscillation and sampling}
A. Eremenko and D. Novikov, \emph{Oscillation of Fourier Integrals with a spectral gap} (arXiv:math/0301060), study the density of sign changes. Venkataramani and Bresler, \emph{Sub-Nyquist Sampling of Multiband Signals: Perfect Reconstruction and Bounds on Aliasing Error} (ICASSP 1998), study periodic nonuniform sampling. We use standard periodization and spectral-gap uniqueness. The specific inference in Theorem III combines the Mellin detection of the two-family average with a test using growth along sampled radii. It makes no claim of a general sampling theorem or an optimal spacing.

\sub{Claim boundary}
Theorem III concerns the explicit term. Its transfer to the original integral and the asserted classification of joint convergence depend on the annular estimates in Section 2.1. The cited comparisons delimit the question and do not establish historical priority.
\clearpage\marksection{A}{A Position charts and absolute integrability}\sect{A \quad Position charts and absolute integrability}
In this appendix $A,B,C$ denote entries of a position column, $q=AC-B^2$, $s_0(q)=\sinh\sqrt q/\sqrt q$, $H(q)=\cosh\sqrt q/s_0(q)$ and $F(q)=q-H(q)^2=-s_0(q)^{-2}$. On the principal strip,
\[
 |2\cosh z-2|=4(\sinh^2(\Re z/2)+\sin^2(\Im z/2))\ge4|q|/\pi^2 .
\]
Thus $|q|\le d=3\cdot10^{-12}$, and the extension by zero causes no boundary term on a bounded position set. Smoothly separate bounded columns from large dyadic shells $L_i$ of the matrix norm, using $L_i=1$ for a bounded column. These scales are distinct from the group cutoff $L$.
\sub{A common rotation}
For each seventh root of unity $t$ conjugate by the unitary matrix with rows $(1,-t),(\bar t,1)$, divided by $\sqrt2$, acting by its adjoint on the left. The upper right entry becomes $i(A+2Bt+Ct^2)/2$. The minimum distance of the nodes is at least $4/7$. Lagrange interpolation on any three bounds $|A|+2|B|+|C|$ by $12(7/4)^2$ times the largest polynomial value in modulus. At most two rotations per large column can give an entry smaller than $1/80$ of its norm. One of seven works for all three. Multiply smooth cutoffs of the squared ratios, zero below $160^{-2}$ and one above $80^{-2}$, and divide by the sum over rotations. The denominator is at least one. The common rotation fixes $o$ and preserves the correlation.
\sub{Position measure}
In a selected chart let $A=L_i a_i$, $p=(B-iH)/A$. Then $|a_i|\asymp1$, $p$ is bounded and
\[
 S(p,l)=\begin{pmatrix}l&0&0\\lp&1&0\\lp^2&2p&1/l\end{pmatrix},\quad
 (A,B,C)^t=S(p,L_i)(a_i,iH,F/a_i)^t .
\]
The maps $(A,p,q)\mapsto(A,B,q)\mapsto(A,B,C)$ have complex determinants $A$ and $1/A$. The measure is $L_i^2d^2a_i\,d^2p\,d^2q$. Use upper half-space coordinates with the lower row paired against the upper row. If the upper row of $\exp X$ is $(U,V)=(2\cosh z-iAs_0p,iAs_0)$, its lower row is $(pU-1/V,pV)$. Hence the image has height $y=(|U|^2+|V|^2)^{-1}\asymp L_i^{-2}$ and horizontal coordinate $x=p-y\bar U/V$. This is within bounded hyperbolic distance of $(p,L_i^{-2})$.

By integration by parts in the spectral variable, each packet and its fixed radial derivatives are $O_M(e^{-d_x}(1+d_x)^{-M})$ at distance $d_x\ge1$, and the packet is even smooth at zero. These estimates also control derivatives of the packet as a function of $\cosh d_x$, as detailed in F.
\clearpage\marksection{A.1}{A.1 Integrating three centers and one height}\sect{A.1 \quad Integrating three centers and one height}
For the common integration point $(Z,t)$ let $d_i$ denote its distance to each of the three images and $d_4$ its distance to $o$. Since the distance from $o$ to image $i$ is $2\log L_i+O(1)$,
\[
 \prod_{i=1}^3(1+\log L_i)^J
 \lesssim_J(1+d_4)^{3J}\prod_{i=1}^3(1+d_i)^J .
\]
Use packet order $3J+2$ to extract the inverse of the left hand side and retain two powers of distance decay on every leg. Write $Y=L_i^{-2}$ and $\widetilde d=d((p,Y),(Z,t))$. Including the position measure, each large column costs at most
\[
 L_i^2\int_{|p|\le C}\frac{tY(1+\widetilde d)^{-2}}{t^2+Y^2+|Z-p|^2}\dd^2p
 \lesssim t\min(1,t^{-2}).
\]
Indeed, $u=|Z-p|/\sqrt{t^2+Y^2}$ gives $\cosh\widetilde d\ge1+u^2$, and
$\int_0^\infty u(1+u^2)^{-1}(1+\log(1+u^2))^{-2}du=1/2$.
For $t>1$ use the bounded area instead. A bounded column has image height bounded above and below and satisfies the same estimate. The remaining $a_i,q_i$ ranges have bounded measure. After all three columns, the fourth leg integrated in $Z$ costs $O(t)$ by the same full-plane bound. With $dt/t^3$ the final integral is
\[
 \int_0^\infty t\min(1,t^{-6})\dd t=3/4.
\]
Thus on each scale tuple the integral is bounded by $C_J\prod_i\W_J(L_i)$. Arbitrary logarithmic weights can be included by increasing $J$. The group cutoffs change the integral only where at least one group log norm is at least $L$, giving an $L^1$ tail $O_J((1+L)^{-J})$.

\sub{The fixed-radius comparison}
For the shifted cusp $|\sin\theta|^{1/2}$ let $d_k$ be its Fourier coefficients at $2k$. Integrating the derivative of $\sin^{3/2}\theta\,e^{-i(2k+1)\theta}$ on $[0,\pi]$ gives
\[
 (4k+5)d_{k+1}=(4k-1)d_k,\qquad k\ge0.
\]
The logarithm of the absolute ratio is $-3/(2k)+O(k^{-2})$ for $k\ge1$. Thus $|d_k|\lesssim(1+|k|)^{-3/2}$ and the absolute tail is $O(Q^{-1/2})$. A shift by $\pi/2$ gives the cosine case. At fixed radius $T$ the volume is $O(T^{18})$, and $|\det Z|^{1/2}\lesssim T^{3/2}$ on the support. The $L^1$ pullback estimate and the angular tail now give (3).
\clearpage\marksection{B}{B Locating the resonant positions}\sect{B \quad Locating the resonant positions}
Take a smooth position window $\eta$ equal to one near either ordered ratio pair $(A_2/A_1,A_3/A_1)=(\omega,\omega^2),(\omega^2,\omega)$ with $\ell(p_j-p_1)$ and all $q_j$ small, where $\ell=(1+|p_1|^2)|A_1|$. Support it in slightly larger such sets with $\ell$ large. Choose the large-column threshold after the radial transition so that $\eta$ has no radial transition on the all-large charts. Set $\eta=0$ in mixed charts. Mixed charts having a bounded column and comparable sizes are compact. Work on the complement of the inner position window.

Write the rows of $Z^\dagger$ as $Nw_i S_i^{-1}$, $S_i=S(p_i,L_i)$, with $S_i=I$ on bounded columns. The normalized $w$ lie in a compact unit annulus. The phase divided by $N$ is $\Re\sum_i w_i U_i$, with $U_i=S_i^{-1}W_i$. Test the following real directions:
\begin{enumerate}
\item individual positive row scalings and opposite rotations of two rows;
\item adding a physical row to another in the real and imaginary directions, divided by $\kappa_{ij}=\max(1,\|S_i^{-1}S_j\|,\|S_j^{-1}S_i\|)$;
\item both real directions of $a_i\partial_{a_i}$ and $\partial_{q_i}$ at fixed $p_i$, or all position derivatives on a bounded column;
\item horizontal translations of a separated center as specified in B.1.
\end{enumerate}
Suppose these derivatives tend to zero on a sequence. For the last test use scale ratios in $[1/n,n]$ and distances $L_i|p_i-p_j|\ge1/n$ from both other centers at step $n$, with all three columns large. Take the largest allowed derivative below $1/n$. Fix discrete labels along a subsequence. For the algebra only, after differentiation, replace $L_i$ by the complex $A_i$ in $S_i$ to read the equations. This is a uniformly bounded diagonal change with bounded inverse. Put
\[
 U=(1,iH,F)^t,\quad V=(1,0,-F)^t,\quad
 R=(3iH',-3F'/F,3iH'/F).
\]
Since $2qH'=H+F$, $\det[U,V,U']=iF$ and $R[U,V,U']=(3i,0,0)$. The first and third tests make the diagonal pairings tend to a common $i\lambda$, $\lambda$ real. A bounded column would force its row to zero and then $\lambda=0$, forcing every row to zero. Hence all columns are large, $\lambda\ne0$, and the transformed rows are $\lambda R(q_i)/3+o(1)$.

For a pair with $|A_i|\le|A_j|$, put $v=A_i/A_j$, $z=A_i(p_j-p_i)$. Direct multiplication gives
\[
 v S_i^{-1}S_j=\begin{pmatrix}1&0&0\\z&v&0\\z^2&2vz&v^2\end{pmatrix},\quad
 v S_j^{-1}S_i=\begin{pmatrix}v^2&0&0\\-vz&v&0\\z^2&-2z&1\end{pmatrix}.
\]
In particular $|v|\kappa_{ij}\lesssim1+|z|^2$ also in the original real scale convention.
\clearpage\marksection{B.1}{B.1 Separation, coalescence and the trace support}\sect{B.1 \quad Separation, coalescence and the trace support}
The two shear equations, multiplied by $v$ and evaluated at $q_i=q_j=0$ up to the perturbation below, yield
\[
 f=i(1+v+v^2-z^2)+(1+2v)z,\quad g=f-3(1+v)z,\quad
 |f|,|g|\le10^{-6}(1+|z|^2).
\]
For clarity, on $|q|\le1$ the series gives $|s_0-1|<0.18$, $|H|\le2$, $|F|\le5$, $|1/F|\le1.4$. Cauchy estimates give $\|R\|_\infty\le50$ on the half disk. On $|q|\le d$ the changes of $R,U$ are at most $200d,10d$ by Cauchy on disks of radius $1/4$, using $|F|\le0.82^{-2}<1.5$. In the two matrix products the change is bounded by $18180d(1+|z|^2)$ by summing nine terms. The vanishing normalized errors absorb the remaining allowance for large $n$.

The first bound and $|f|\ge|z|^2-3|z|-3$ imply $|z|<6$. If $|v|\le1/2$, the difference gives $|z|<5\cdot10^{-5}$, contradicting $|1+v+v^2|\ge1/4$. Hence scales are comparable and $E(p_j-p_1)$ bounded, $E=\max L_i$. If the limiting normalized centers do not coincide, one point is separated from both others. For it translate $p_i$ by $te/L_i$, $e=1,i$, and its normalized row by right multiplication by $\exp(teJ)$, with $J_{21}=1,J_{32}=2$ the only nonzero entries. This keeps the physical row fixed. Its phase derivative is the real projection of $e\lambda a_i RJU/3+o(1)$, where $RJU=-3/F=3s_0^2$. Both projections cannot vanish. Thus the normalized centers coalesce.

At the limit $z=0$, each ratio is within $2\cdot10^{-6}/\sqrt3$ of a primitive cube root by separation of the roots. Inverting a ratio and using the third pair shows $b_j=A_j/A_1$ are within $3\cdot10^{-6}$ of the two ordered patterns. Put $D_j=\operatorname{diag}(b_j,1,b_j^{-1})$. All shears now have bounded denominators. The matrix of pairings is $i\lambda I$, so reversing the product gives $\sum D_jU_jR_jD_j^{-1}=3iI$. Entry $(1,1)$ and the differences $(1,2)-(2,3)$ and $(2,1)-(3,2)$ as detailed in Appendix O give
\[
 \sum G_0(q_j)=\sum b_jG_+(q_j)=\sum b_j^{-1}G_-(q_j)=0,
\quad
 \begin{array}{l}G_0=H'-1/3,\\G_+=(F'-HH')/F,\\G_-=HH'-F'.\end{array}
\]
Their linear coefficients are $(-2,9,9)/45$. Divide each function by its linear term, extending at zero. Each ratio differs from one by at most $4500d$ by Cauchy, since $|G_i|\le25$ on the half disk. The resulting coefficient matrix on $(q_j)$ differs from the three-point Fourier matrix in row norm by at most $3(4\cdot10^{-6}+9000d)<1.3\cdot10^{-5}$. The Fourier inverse has row norm one. Thus $q_j=0$ exactly and the ratios are exact roots, contradicting the exterior support. This proves a fixed positive gap.
\clearpage\marksection{O}{O The coalesced equations and the exterior gap}\sect{O \quad The coalesced equations and the exterior gap}
\sub{Extraction of the trace equations}
In B.1 one must subtract entries with the same diagonal weight. Transposed entries carry reciprocal weights. Pairing opposite entries would therefore fail to give the two weighted equations.

Write $D(b)=\operatorname{diag}(b,1,b^{-1})$ and $A(b,q)=D(b)U(q)R(q)D(b)^{-1}-iI$. Direct multiplication gives
\[
 \begin{array}{ll}
 A_{12}=-3b F'/F,& A_{23}=-3b HH'/F,\\
 A_{21}=-3b^{-1}HH',& A_{32}=-3b^{-1}F'.
 \end{array}
\]
Hence $A_{11}=3iG_0$, $A_{12}-A_{23}=-3bG_+$ and
$A_{21}-A_{32}=-3b^{-1}G_-$ with the functions in B.1. All three extraction maps are independent of the column label. In particular they apply to the sum. Since
\[
 HH'=1/3+q/15+O(q^2),\qquad F'=1/3-2q/15+O(q^2),
\]
the slopes are $\alpha=(-2/45,1/5,1/5)$.

\sub{A local residual bound}
Suppose $b_1=1$ and $b_2,b_3$ lie within $3\cdot10^{-6}$ of the two distinct ordered roots in B.1. For $|q_j|\le d$ put $E_0=\sum_j A(b_j,q_j)$ and let $e$ be its largest absolute entry. Then
\[
 \max_j |q_j|\le 8e .
\]
Indeed $|H|\le2$, $|F|\le1.5$, $|1/F|\le1.4$ on the unit disk. On the half disk $|H'|\le4$, $|F'|\le3$, so each extracted function is bounded by 25. Writing $G_i(q)=\alpha_i q\,r_i(q)$ with $r_i(0)=1$, Cauchy's coefficient estimate gives
\[
 |r_i(q)-1|\le\frac{100d}{|\alpha_i|(1-2d)}<4500d.
\]
The estimate uses the full Taylor tail, including complex $q$.
\clearpage\marksection{O.1}{O.1 From a small residual to the gap}\sect{O.1 \quad From a small residual to the gap}
Let $M$ have rows $(r_0(q_j))_j$, $(b_jr_+(q_j))_j$ and $(b_j^{-1}r_-(q_j))_j$. The three extracted equations divided by their slopes give
\[
 \|M q\|_\infty\le
 \max\{1/(3|\alpha_0|),2/(3|\alpha_+|),2/(3|\alpha_-|)\} e
 = 7.5e .
\]
The reciprocal ratios differ from the reciprocal roots by at most $4\cdot10^{-6}$. The induced infinity norm of the difference from the unnormalized Fourier matrix is less than $1.3\cdot10^{-5}$ by B.1. Its Fourier inverse has row sum norm one. The geometric series for the perturbed inverse gives the stated bound since $7.5/(1-1.3\cdot10^{-5})<8$.

\sub{Closing the contradiction}
Consider the sequence of B with all normalized tests tending to zero under its expanding eligibility rule. The frame identity follows from $F'=1-2HH'$ and $2qH'=H+F$. After shear comparability, a noncoalescing triple has a singleton among its limiting clusters. Its two horizontal tests see the real and imaginary projections, up to sign, of $\lambda a_i s_0(q_i)^2$. The modulus is bounded below along the subsequence since $\lambda\ne0$, $|a_i|\gtrsim1$ and $|s_0|\ge0.82$. Thus every normalized difference tends to zero.

Pass to limiting ratios and traces. For each ordered smaller-to-larger ratio $v$, $|1+v+v^2|\le10^{-6}$ by B.1. Factoring this polynomial shows the nearest root is within $2\cdot10^{-6}/\sqrt3$. Inversion increases this error by at most a factor two. If $b_2,b_3$ were near the same root, their quotient would be within $10^{-5}$ of one, violating the third pair test.

Let $C$ have columns $D_j U_j$ and $B$ have rows $R_j D_j^{-1}$. In the common frame the limiting row factors are $\lambda/3$ times those rows. The diagonal tests and both shear projections therefore give $BC=3iI$. This implies $CB=3iI$ and $E_0=0$. The residual bound forces every limiting $q_j=0$. The exact shear polynomials at $z=0$ now force the exact ordered roots. The sequence enters the interior where $\eta=1$, contradicting exterior support. The gap is existential. The constant eight controls the coalesced matrix residual only and is not a numerical lower bound on phase derivatives.
\clearpage\marksection{C}{C The first frequency derivative}\sect{C \quad The first frequency derivative}
The all-bounded chart is handled by rapid Fourier decay of a compact smooth pullback. Otherwise order the scales $E\ge B\ge C\ge1$, putting $p_i=0$ on bounded columns. Before any frequency partition write the dual rows as $x_i S_i^{-1}$. Integrate once in the real or imaginary direction of $x_{1a}$ with phase derivative bounded below, selected using $|a_1|\asymp1$. Choose the projection by a smooth position partition. The physical direction is $(1/E,0,0)$ or its imaginary multiple. Only the symbol and physical window are differentiated.

For finite $Q$ the symbol along each affine determinant line is locally absolutely continuous, including a possible square-root zero. For the complete symbol the same holds with the real part in place of the complex argument. There is no boundary mass. In the shifted angular series, $k|d_k|$ decreases to zero for $k\ge1$ by A. Splitting at $1/|\cos\theta|$, summing the first part absolutely and applying Abel summation to the rest yields $|a'_Q(\theta)|\lesssim|\cos\theta|^{-1/2}$. Thus $|\nabla V_Q(z)|\lesssim|\Re z|^{-1/2}$ almost everywhere, uniformly in $Q$.

Now set $x_i=Nw_i$ on dyadic shells $N\ge1$, including a lowest ball. For $|\gamma|=1$ let $W_0=\bar\gamma\det[w_i S_i^{-1}]$, $P_0=\Re W_0$ and $H_0$ the largest modulus of its polynomial coefficients. The sum $A_0$ of the absolute cofactor coefficients for the chosen derivative satisfies, with $D=\max|p_i-p_j|$,
\[
 A_0\lesssim(B/E)(1+CD),\quad
 H_0\ge\max(E/C,5C^2D^2/16).
\]
In the cofactor calculation the first row becomes $(1/E,0,0)$ up to phase, with coefficients $C/E,B/E,2BC(p_3-p_2)/E$ up to signs. Taking rows three, two, one from the three inverse bases gives $E/C$. Two third rows and one second row give coefficients of modulus $L_iL_j|(p_i-p_j)(p_i+p_j-2p_k)|$. Map a farthest pair to $0,1$, with third point $z$. Use that pair if $|1-2z|\ge1/2$ and the pair $0,z$ otherwise, since then $|z|>1/4$ and $|z-2|>5/4$.

On a fixed bounded box, $\int f(P_0)\,dw\lesssim H_0^{-1}\|f\|_1$ for nonnegative integrable $f$. Choose the three complex variables in a largest monomial. Integrate along a rotated real axis of the first variable. Its complex slope is affine in the second, with slope affine in the third and final coefficient of modulus $H_0$. Twice use $\int_{|z|\le c}|az+b|^{-1}d^2z\lesssim_c|a|^{-1}$. The zero slopes occur on null sections. Since $|P_0|\lesssim H_0$, the integrated differentiated symbol costs $O(N^{1/2}A_0/\sqrt{H_0})=O(N^{1/2})$.
\clearpage\marksection{C.1}{C.1 Uniform adjoints and exterior summation}\sect{C.1 \quad Uniform adjoints and exterior summation}
When the derivative hits $\varphi(Z/S)$, its cost is $O(1/(ES))$. The symbol is $O(N^{3/2}\sqrt{EBC})$. Since the third entry of the first physical row is $NEw_{1c}$, the window imposes $|w_{1c}|\lesssim S/(NE)$, also after a fixed rotation by norm equivalence. Writing $x=NE/S$, the integrated cost is
\[
 O\left(N^{1/2}\frac{\sqrt{EBC}}{E^2}x\min(1,x^{-2})\right)=O(N^{1/2}).
\]
The gap in B.1 permits a smooth partition using squared directional derivatives and fixed thresholds. First select separated horizontal directions, restricting to comparable scales and normalized separation at least a fixed $\sigma>0$. Use a smooth transition with the gap and separation thresholds halved. Take these cutoffs successively, multiplying by the complements of earlier ones. On the remaining set some direction at fixed centers has a uniform gap. Only there introduce the shear normalizations. This order avoids differentiating a maximum of center-dependent coefficients. On a horizontal patch the scale ratios are bounded, so all derivatives of the other horizontal cutoffs along that flow are bounded.

For a moving center split at $L_i|Z_0-p_i|$ between $\sigma/8$ and $\sigma/4$, where $(Z_0,t)$ is the common integration point. On the near patch translate $Z_0$ with $p_i$; on the other patch leave it fixed. These constant translations and the nilpotent row flow have zero divergence. In the near patch the large displacement cancels and other centers are separated. On the far patch the moving leg has horizontal separation at least a fixed multiple of $1/L_i$ for large $L_i$. Bounded scales are harmless. The exact image error $x_i-p_i$ and height have fixed derivatives of order $O(L_i^{-2})$ in the normalized coordinates of A. Thus differentiating the distance cosines costs a bounded multiple of themselves. This retains the majorant of A.1. The group log norm has bounded positive-order derivatives since the matrix divided by $L_i$ is bounded away from zero on a large chart.

Along the horizontal flow the physical row and the initial derivative direction are constant. Fixed-center shears preserve the determinant, and the diagonal flows multiply it by a positive real scalar. The differentiated symbol transforms with degree $-1/2$ in that scalar. This holds weakly by changing variables in the flow using the integrability from C. The cofactor is a quadratic polynomial acted on by bounded linear fields, so its coefficient sum stays $O(A_0)$ at each fixed order. Window derivatives along physical row operations involve bounded physical rows divided by $S$ on their support.

Repeating a single selected adjoint 24 times on each high shell gives $N^{18+1/2-24}=N^{-11/2}$. The lowest ball needs no repetition. The support forces $EN\gtrsim S$. Either $E\gtrsim\sqrt S$ or $N\gtrsim\sqrt S$. The product of logarithmic weights in A.1 and the geometric frequency sum give $O_K(\W_K(S))$ by taking $J>K+1$.
\clearpage\marksection{D}{D Common coordinates and the second exterior}\sect{D \quad Common coordinates and the second exterior}
Inside $\eta$ put $P=p_1$, $H_P=1+|P|^2$, $\ell=H_P|A_1|=rb$, $m=r/b$, $p_j=P+X_j/\ell^2$, $X_1=0$. Set $a_1=e^{i\alpha}/H_P$ and $a_j=a_1\omega^{\epsilon(j-1)}e^{t_j}$ for $j=2,3$, so $A_j=\ell a_j$. Factoring $S(P,\ell)$ from the physical position matrix gives a matrix $U$ with columns
\[
 U_j=(a_j,iH(q_j)+a_jX_j/\ell,
 [q_j+(iH(q_j)+a_jX_j/\ell)^2]/a_j)^t .
\]
At $X/\ell=t_j=q_j=0$, $\det U=D_*=\pm3\sqrt3$. Choose the position window small enough that $U,U^{-1}$ remain uniformly bounded. Its smallness is allowed by B.1, which identifies the limiting zero set exactly.

Use $Z^\dagger=NW' S(P,\ell)^{-1}$ with $W'$ on a unit annulus, now allowing all dyadic $N>0$. Put $M=W'U$, $\Pi=M-i\Im(\tr M)I/3$. The real phase is $N\Re\tr M$. The direction window $\nu$ is one for $\|\Pi\|/\|M\|$ sufficiently small. On the support of $1-\nu$ let
\[
 A=\Pi^\dagger/\|\Pi\|_F^2,\qquad XW'=AW'.
\]
Then $X\Re\tr M=1$, $\tr A$ is real, and $X\det W'=(\tr A)\det W'$ even at singular matrices. The flow scales the determinant by a positive factor. Thus the symbol $B_Q=V_Q(\bar\gamma\det W')$ satisfies $XB_Q=(\tr A)B_Q/2$ weakly. Each adjoint on the remaining amplitude is
\[
 -(iN)^{-1}\left[X+\operatorname{div}X+\tfrac12\tr A\right].
\]
The denominator in $A$ stays away from zero. Since $XZ^\dagger=AZ^\dagger$, iterated derivatives of $Z^\dagger/S$ are bounded on the support, regardless of the size of $N\ell/S$. The volume and symbol cost $N^{39/2}$. For $N<1$ take this bound directly, and for $N\ge1$ apply 24 adjoints to get $N^{-9/2}$. Both tails sum. Using $\ell N\gtrsim S$ and A.1 finishes the second exterior estimate.

On $\nu$, $M$ is close after normalization to either sign of $iI/\sqrt3$. The local logarithm of a matrix near the identity splits into scalar and traceless parts. Absorbing the real scalar into a radial variable $s>0$ gives the two charts
\[
 Z^\dagger=mi\sigma s e^{i\theta}\exp(Y)(\det U/D_*)^{1/3}U^{-1}S(P,\ell)^{-1},
 \quad \tr Y=0,\quad \sigma=\pm1 .
\]
Use the cube-root branch near one. The last component of each row before the final inverse basis change is bounded below in modulus by a constant times $ms$. Thus $\|Z\|\asymp m\ell s=Ss$, as required in Section 3.
\clearpage\marksection{J}{J Compatibility of the local constructions}\sect{J \quad Compatibility of the local constructions}
\sub{J.0 \quad Partitions and repeated integration}
There are three different choices of direction in the exterior calculation. Their order matters. The following construction specifies the cutoffs used in B and C.

First select the common rotation and the three position scales. On a large chart the physical norm is at most a fixed multiple of the upper right entry, by the support of the rotation cutoff. Thus increasing the starting scale of the large charts forces $\ell$ above any fixed radial threshold in B. On patches with a bounded column all three position derivatives of that column are available, without a ratio cutoff. For a fixed rotation the transformed physical column divided by its dyadic scale has coordinates
\[
 a_i,\qquad a_ip_i+iH(q_i)/L_i,\qquad
 a_ip_i^2+2iH(q_i)p_i/L_i+F(q_i)/(L_i^2a_i).
\]
All fixed normalized derivatives are bounded on the chart. Each candidate rotation in the partition denominator of A is a fixed linear map on these entries. The denominator stays at least one and no derivative of a maximizing index is taken.

Next, on $1-\eta$, perform the single frequency integration by parts in C before inserting any dyadic frequency window. For this integration the derivative is in the frequency variable itself, with reciprocal phase coefficient. In particular, the cutoff choosing a real or imaginary component depends only on position. Position derivatives of that reciprocal are bounded since the component is bounded below on its patch. Inserting a frequency shell first would produce an additional differentiated shell term. Absolute continuity along the chosen lines justifies the order at finite group cutoff. Passage to infinite group cutoff at fixed dual radius follows from A.1.

Finally fix the integer $n_0$ given by the contradiction argument of B. On the high frequency unit annulus use a product cutoff for each candidate separated direction. Require the scale ratios in the admissible finite range, both distances $L_i|p_i-p_j|$ at least $1/(2n_0)$, and the absolute normalized directional derivative at least $1/(2n_0)$. Take it equal to one when both distance and gradient tests reach $1/n_0$. Use successive products of the complementary cutoffs to obtain the unused weight. Where this weight is nonzero the fixed-center directions have maximum at least $1/n_0$, since otherwise the original test gives a horizontal cutoff equal to one. The same lower bound holds on the closure. Split that weight by smooth thresholds of the squared fixed-center derivatives normalized by their sum.

The coefficients $\kappa_{ij}$ occur only in this last split, where all centers are fixed. On the earlier patches horizontal derivatives of $\ell(p_i-p_1)$ cost only bounded ratios of scales. During a separated translation the original physical row is fixed by $\exp(teJ)S(p_i+te/L_i,L_i)^{-1}=S_i^{-1}$. In particular the initial frequency derivative direction $(1/L_i,0,0)$ does not move. This prevents a second transverse derivative of the cusp.
\clearpage\marksection{J.1}{J.1 Derivatives and integration at the common point}\sect{J.1 \quad Derivatives and integration at the common point}
For the position exterior, all derivatives below are along the one selected flow on each patch. For a separation test with lower bound $\sigma$ use the near and far fields of C.1. With $d_j$ the distance to the common point, write
\[
 \cosh d_j=\frac{B_j^2}{2ty_j},\qquad
 B_j^2=t^2+y_j^2+|Z_0-x_j|^2 .
\]
On the near patch the relative displacement of the selected center differentiates to $O(L_j^{-2})$ at every positive order. On the far patch $B_j\gtrsim_\sigma L_j^{-1}$ absorbs the center speed. For another center on the near patch the separation is at least $3\sigma/(4L_i)$ before image corrections. These corrections are $O(L_j^{-2})$ and the scales are comparable. Bounded scales instead use the height lower bound. The fourth leg has $B_4\ge1$. It follows by the product rule that each derivative of $B_j^2$ is $O(B_j^2)$ and those of the height inverse are $O(y_j^{-1})$. Thus A.1 applies after the repeated adjoints. Smooth densities under a change of variables belong to the amplitude; the adjoint of a real field $T$ includes $\operatorname{div}T$.

\sub{Mixed derivatives inside the resonant chart}
Write $d\lambda_0=d^2Z_0\,dt/t^3$ and
\[
 B_0=\ell^{-2}t\W_J(\ell)\prod_j K_t(Y_j),\qquad
 \mathcal L A=-T(cA),\qquad c=(i\ell sT\psi)^{-1}.
\]
The bounds in F hold for the derivatives of the amplitude before integration. The reciprocal has $|T^j\partial_{v,\theta,s}^\beta c|\lesssim D_0^{-j}$ since $T\psi$ contains a factor $\ell^{-1}$ and $s$ stays in a positive annulus. For the selected leg differentiate its distance numerator before division. A derivative of the large main displacement costs $D_0^{-1}$ relative to the numerator; every other horizontal derivative hits a bounded correction or a height with a factor $\ell^{-2}$ at fixed $v$. For unselected legs the main displacement does not change. Differentiating also in $v$ leaves these bounds unchanged since the heights are bounded below and their defining denominators are smooth on a fixed compact chart.

Expanding products, for any fixed required $j,\beta,n$,
\[
 |T^j\partial_{v,\theta,s}^\beta\mathcal L^n A|
 \lesssim D_0^{-j-n} B_0 .
\]
This follows inductively by distributing the new $T$ across the coefficient and all previous factors. No derivative acts on the majorant. The bound is independent of $v,\theta,s$ on the patch. Multiplying by $b^{2n}$ and integrating $B_0$ gives the $M_N$ bound of Section 3 with $n=N$ for $u_D>1$ and $n=0$ otherwise. In Section 6.1 one may take the angular norm at fixed $(Z_0,t)$ first, then integrate its upper bound. The integrated estimate does not require swapping a supremum with an integral in the reverse direction.
\clearpage\marksection{N}{N Exterior estimates with a group tail}\sect{N \quad Exterior estimates with a group tail}
\sub{Proposition N.1}
Use the trace support and annular windows of Sections 1--3. Denote by $I_{\rm ext}$ the sum on $(1-\eta)$ and $\eta(1-\nu)$, with the chart partitions in A. For $S\ge1$, $|\gamma|=1$, $1\le Q,L\le\infty$ and any fixed $K>0$,
\[
 \begin{split}
 |I_{\rm ext}(Q,S,L)|&\lesssim_K(1+\log S)^{-K},\\
 |I_{\rm ext}(Q,S,L)-I_{\rm ext}(Q,S,\infty)|
 &\lesssim_K(1+\log S+L)^{-K}\qquad(L<\infty).
 \end{split}
\]
The second estimate uses the same chart windows in both terms. It applies before summing the dual annuli. We give the partition and transport argument in detail, using the position majorant A.1, the gap calculation B--B.1 and the coefficient estimate C.

\sub{Partition with smooth shear coefficients}
Take the position scales as discrete labels. Sorting for C amounts to choosing a largest index, with ties settled by index, without changing the reference column in $\eta$. For the shear from $j$ to $i$ one may replace $\kappa_{ij}$ by
\[
 k_{ij}=(1+\|S_i^{-1}S_j\|_F^2+\|S_j^{-1}S_i\|_F^2)^{1/2}.
\]
This is smooth and uniformly comparable to the original maximum by equivalence of norms in fixed dimension. The contradiction sequence of B is unchanged: every previously normalized shear derivative still tends to zero if the new ones do. In particular the same limiting coalescence and trace equations apply. Fix a possibly smaller gap $g>0$ and fixed eligibility thresholds as in J, with the gap test taken on a slightly enlarged closed unit annulus. No bound on a horizontal derivative of $k_{ij}$ will be needed.

Here is the covering argument. Write $h$ for the phase divided by $N$. Choose a smooth $0\le\chi\le1$ equal to zero below $1/4$ and one from $1$ onwards. For each eligible horizontal field $T_i$, let $u_i$ be $\chi((T_i h/g)^2)$ times the two analogous squared separation tests at the thresholds of J. Ineligible scale tuples have $u_i=0$. Use weights $u_i\prod_{j<i}(1-u_j)$. The residual $w=\prod_i(1-u_i)$ can be positive only where some fixed-center field $F_a$ has $|F_a h|\ge g$, by the gap. This lower bound on the maximum persists on $\supp w$.

\clearpage\marksection{N.2}{N.2 Stability of the partition and the cusp}\sect{N.2 \quad Stability of the partition and the cusp}
Split $w$ with weights $w\chi((F_a h/g)^2)/\sum_b\chi((F_b h/g)^2)$, extended by zero off the support where necessary. The denominator is at least one on $\supp w$. The weights telescope to a partition and each selected derivative has modulus at least $g/2$ on its support.

On fixed-center patches the matrices $S_i$ are constant along the selected field, including on bounded columns where $S_i=I$. In normalized rows the shear has coefficient $S_j^{-1}S_i/k_{ij}$ of bounded norm. Position derivatives at fixed centers act on compact normalized variables. Horizontal test derivatives there are smooth functions of those variables and the rows, since the row generator is $eJ$ and the normalized column is independent of its center. Thus the fixed-center partition has bounded derivatives along its selected field. On a horizontal patch only earlier horizontal tests occur. Their transition derivatives are bounded by scale comparability and the fixed thresholds, even when a separation is large since the cutoff is then constant. The same argument applies to the position window on its transition, where the ratios and scaled differences are bounded. The common-point split in C.1 depends on $L_i(Z_0-p_i)$, which has bounded speed under either choice of translation. J.1 then retains A.1 for the differentiated packets. In all cases the reciprocal phase derivative and the divergence terms have bounded derivatives of each required order.

\sub{Transport after the first frequency derivative}
Use the first integration in C before the frequency shells. On a shell put $P=\bar\gamma\det[w_i S_i^{-1}]$ and let $B$ be its complex cofactor polynomial in the selected normalized row direction, including the constant phase. The two terms, apart from bounded smooth factors, have the forms
\[
 N^{1/2}\,dV_Q(P)[B]\,\varphi(Z/S),\qquad
 N^{3/2} V_Q(P)\,(ES)^{-1}\varphi_1(Z/S)
\]
with $\varphi_1$ a directional derivative. The differential is real linear. For the complete symbol define it arbitrarily on the null set $\Re P=0$. By C,
\[
 \int_{\rm box}\|dV_Q(P)\|\,dw\lesssim H_0^{-1/2},
 \qquad A_0 H_0^{-1/2}\lesssim1 .
\]
The latter follows from $B_{\rm scale}/E\le1$ and $\sqrt{H_0}\gtrsim 1+CD$, with $B_{\rm scale}$ denoting the middle scale in C.

\clearpage\marksection{N.3}{N.3 Iteration and joint summation}\sect{N.3 \quad Iteration and joint summation}
Let $F$ be the selected field, with flow $\Phi_t$. Then $P\circ\Phi_t=e^{at}P$ with $a=1$ for a single positive row dilation and zero for the other fields. In the moving-center case the identity
\[
 (I+teJ+t^2e^2J^2/2)S(p_i+te/L_i,L_i)^{-1}=S_i^{-1}
\]
keeps both $P$ and $B$ fixed. For fixed centers, $F^jB$ has coefficient sum $O_j(A_0)$ since the normalized row generator is bounded and linear. Positive homogeneity gives, in the weak sense,
\[
 F^j\{dV_Q(P)[B]\}=dV_Q(P)[(F-a/2)^jB].
\]
Indeed pull back along the flow first. The differential scales by $e^{-at/2}$ and only the polynomial argument remains to differentiate. The box estimate on a slightly enlarged patch supplies local integrability for all these derivatives, so testing against smooth compact functions and changing variables proves the identity with the usual divergence term. This avoids any second transverse differentiation. The undifferentiated symbol scales by $e^{at/2}$. All iterated window derivatives retain the support and size bounds of C.1 because physical row operations have bounded coefficients. Consequently each adjoint costs $N^{-1}$ with the same integrated symbol bounds. A temporary common-point cutoff of radius tending to infinity can be removed using A.1 since the translation speed is bounded.

The first exterior thus has frequency weights $1$ on the lowest ball and $N^{-11/2}$ on high shells after 24 steps. On the second exterior the flow of D instead multiplies the determinant by $\exp(\int_0^t\tr A(\Phi_u)\,du)>0$. Its smooth multiplier and all fixed derivatives are bounded locally on the separated patch. The same change of variables proves the weak identity there, giving weights $N^{39/2}$ below one and $N^{-9/2}$ above. All weights have summable logarithmic moments.

Finally $S\lesssim E\max(1,N)$ on both supports, with $E$ comparable to $\ell$ in D. For the group difference the differentiated factors require $L\le 2\log E+O(1)$. Thus the requested weight is absorbed by a constant times $(1+\log E)^K(1+\log^+ N)^K$. A.1 with order $J>K+2$ sums the position scales. The compact all-bounded case has rapid decay and zero group difference for large $L$. Passing first from finite group radius at fixed $S$ by A.1 proves N.1. This argument does not use the stationary expansion inside $\eta\nu$.
\clearpage\marksection{E}{E The stationary point and its density}\sect{E \quad The stationary point and its density}
The normalized phase is $\psi=\Re(i\sigma e^{i\theta}\Phi)$ with
$\Phi=(\det U/D_*)^{1/3}\tr e^Y$. Let $v=(t_2,t_3,q_1,q_2,q_3,Y)$ consist of 13 complex variables using two free diagonal and six off-diagonal entries for $Y$. At the base point $v=0,X=0$, $\Phi=3$. The rows of $U^{-1}$ are $(1/a_j,-i,-a_j)/3$. Contracting each first variation with the corresponding row shows that the first $v$ derivatives vanish. The variation in $X_j/\ell$ is $(0,a_j,2i)^t$, so its contraction is $-ia_j$.

For the five position variables take the Hessian of $\log\det U$ since the first derivatives vanish. Write $B_j=U^{-1}\partial_jU$. The entries are $\tr(U^{-1}\partial_{jk}U-B_j B_k)$. At $X=0$ cancel the common scale by a determinant-one diagonal change. Substitute $H=1+q/3-q^2/45+O(q^3)$, $F=-1+q/3-q^2/15+O(q^3)$ in the columns $(a_j,iH,F/a_j)^t$. For the positive family this gives the block matrix with blocks
\[
 T=\tfrac13\begin{pmatrix}2&-1\\-1&2\end{pmatrix},\qquad
 C=\tfrac19\begin{pmatrix}\omega^2&1&\omega\\\omega&\omega^2&1\end{pmatrix},
 \qquad D=(9I-5{\bf1}{\bf1}^t)/135.
\]
The other family is conjugate. Here $C^tT^{-1}C=0$ by $1+\omega+\omega^2=0$, with ordinary transpose. Hence the determinant is $(-2/45)(1/15)^2/3=-2/30375$. The mixed block with $Y$ vanishes. The quadratic form $\tr(Y^2)/2$ has Hessian determinant $3(-1)^3=-3$. The full complex determinant is $6/30375$.

For $B=i\sigma e^{i\theta}\Phi''$, the real Hessian has blocks $\Re B,-\Im B;-\Im B,-\Re B$. It anticommutes with the complex structure and has determinant of modulus $|\det B|^2$. This proves the signature and density in (4). The implicit function theorem gives a unique local $v_*=O(|X|/\ell)$ independent of $s,\theta$. The critical value satisfies
\[
 \Phi_* = 3-i(a_2^0X_2+a_3^0X_3)/\ell+O(|X|^2/\ell^2),
 \qquad a_j^0=a_1\omega^{\epsilon(j-1)} .
\]
Consequently the derivative of $h$ at zero is close to $-3\sigma$.

The change from $d\log s+i\,d\theta,y_1,y_2$ to the three diagonal variations has rows $(1,1,0)$, $(1,0,1)$, $(1,-1,-1)$, giving real density 9. Right multiplication contributes $|D_*|^{-6}$. Suppressing the external variables, the dual measure at the base is $9|D_*|^{-6}m^{18}s^{17}ds\,d\theta\,dY$. The symbol contributes $|D_*|^{-1/2}|\gamma|^{1/2}(ms)^{3/2}|\sin3\theta|^{1/2}$ for real $\gamma$. The position measure contributes $(\ell/H_P)^6\ell^{-8}db/b$ times the other coordinate measures by A.
\clearpage\marksection{F}{F Uniform bounds before stationary phase}\sect{F \quad Uniform bounds before stationary phase}
Write the common integration point as $(P+\ell^{-2}Z_0,\ell^{-2}t)$, preserving $d^2Z_0\,dt/t^3$. In these coordinates the three image heights $y_j$ stay in a fixed positive interval and the centers are $X_j+d_j$. In fact, dividing the two upper row entries in A by $\ell$ gives
\[
 U'_j=2\ell^{-1}\cosh\sqrt{q_j}-ia_js_0(q_j)p_j,\quad V'_j=ia_js_0(q_j),
 \qquad y_j=(|U'_j|^2+|V'_j|^2)^{-1},\quad
 d_j=-y_j\overline{U'_j}/V'_j .
\]
The denominator stays away from zero. Put $Y_j=X_j-Z_0$, $K_t(Y)=t/(1+t^2+|Y|^2)$ and $A_j=(y_j^2+t^2+|Y_j+d_j|^2)/(2y_jt)$. The packet as a function of $A$ obeys
\[
 |\partial_A^k f_w(\operatorname{arcosh} A)|
 \lesssim_{k,M} A^{-1-k}(1+\operatorname{arcosh} A)^{-M}.
\]
This follows by even smoothness at one and by iterating $(\sinh d)^{-1}\partial_d$ away from one.

On a large horizontal shell at least one $|Y_j|\gtrsim D_0$ since $X_1=0$. Select such a leg by smooth cutoffs of $|Y_j|^2/D_0^2$, choosing successively and retaining the unused portion. The derivatives of these cutoffs cost $D_0^{-1}$. For leg 2 or 3 move just $X_j$. For leg 1 move $X_2,X_3,Z_0$ together. On a bounded shell use $X_2$. Only the selected main difference moves. Choose a real or imaginary component of each direction $T$ on finitely many external angle patches. By E, the three complex coefficients at the base are proportional to $\omega,\omega^2,-1$ up to order. Thus $|\ell sT\psi|\gtrsim1$ throughout a small patch and fixed derivatives of its inverse cost $D_0^{-1}$ per horizontal derivative, since $D_0\lesssim\ell$.

The selected numerator has size at least a constant times $1+t^2+D_0^2$ on large shells, so each main derivative costs $D_0^{-1}$. Other height and center derivatives in $X$ cost $\ell^{-2}$ at fixed $v$. Smooth phase and window factors in $X/\ell$ cost $\ell^{-1}$. The fourth leg has a factor $\ell^{-2}t$ and each $Z_0$ derivative costs $\ell^{-2}$. Since the first and fourth distances dominate $|\log t|-O(1)$ and $|\log(t/\ell^2)|$, all required mixed derivatives of the smooth amplitude obey
\[
 |T^k\partial_{v,\theta,s}^{\beta} A|
 \lesssim_{k,\beta,J} D_0^{-k}\ell^{-2}t\,\W_J(\ell)\prod_j K_t(Y_j).
\]
The group windows satisfy the same smooth coefficient bounds because normalized matrix entries are bounded and the upper right entry stays away from zero after division by $\ell$.
\clearpage\marksection{U.3}{U.3 A uniform horizontal partition}\sect{U.3 \quad A uniform horizontal partition}
\sub{Shell variable and the shared point}
For F and M take smooth dyadic shells of
$D_X=(1+|X_2|^2+|X_3|^2)^{1/2}$, with $D/2\le D_X\le2D$ and $D\ge1$. In particular $D\lesssim\ell$ independently of $Z_0$. For $D\ge4$,
\[
 \max_j|Y_j|\ge\tfrac12\max_{j=2,3}|X_j|
 \ge (D^2/4-1)^{1/2}/(2\sqrt2)>D/8 .
\]
Use smooth functions of $|Y_j|^2/D^2$ equal to one from $1/64$ onwards and zero up to $1/256$. Take the first function, then each successive one times all earlier complements. Their sum is one, even when $|Z_0|$ is arbitrarily large. Every positive derivative of an individual switch is supported where $|Y_j|\asymp D$. The shell functions themselves have bounded scaled derivatives, including along the simultaneous translation of $X_2,X_3,Z_0$. For $D<4$ a fixed translation of $X_2$ suffices.

\sub{Choosing a projection uniformly}
At the base of E the two real translations in each complex direction have phase derivatives whose squared sum, after multiplying each derivative by $\ell$, is $|a_1|^2$. For the simultaneous direction use $a_2^0+a_3^0=-a_1$. This holds for every angle since multiplication by $i\sigma e^{i\theta}$ preserves modulus. Choose the component using the base at $\theta=0$, by a smooth partition supported where its absolute scaled derivative exceeds $|a_1|/2$. By compactness of the external parameters and $|a_1|=1/H_P$ bounded below, shrink the angular and position patches so this lower bound becomes $|a_1|/4$ throughout. The radial factor is bounded below separately. The choice depends only on external data and the selected leg.

\sub{Uniform integration}
After (M1), the remaining integral of the majorant divided by $\ell^{-2}\W_J(\ell)$ is at most
\[
 \int_0^\infty t^{-2}\prod_{j=1}^3\|K_t\|_{L^3(\R^2)}\,dt
 =\frac\pi2\int_0^\infty\frac{t\,dt}{(1+t^2)^2}=\frac\pi4 .
\]
This bound holds before integration in $X$ and after taking the indicated smooth derivative bounds. The shell volume is $O(D^4)$. The calculation verifies the partition and integration steps of M--G. It leaves the stationary remainder and the successive model replacements for separate review.
\clearpage\marksection{M}{M Mixed derivatives on a resonant patch}\sect{M \quad Mixed derivatives on a resonant patch}
\sub{Lemma M.1 (fixed finite orders)}
Work in the coordinates of D--F with the leg and real direction selected in F. Write $D=D_0$, $z=(v,\theta,s)$ in real coordinates, $P_D=DT$ and $c=(i\ell sT\psi)^{-1}$. The dyadic labels are held fixed. Let $A$ be the smooth amplitude of F, excluding the oscillatory exponential, angular series and external scale factors. Put
\[
 B_0=\ell^{-2}t\,\mathcal W_J(\ell)\prod_{j=1}^3 K_t(Y_j),
 \qquad \mathcal L A=-T(cA).
\]
For every fixed $n,k\ge0$, multi-index $\beta$ and $J\ge0$,
\[
 |T^k\partial_z^\beta\mathcal L^n A|
 \le C_{n,k,\beta,J}D^{-n-k}B_0 . \tag{M1}
\]
Constants may depend on the fixed chart, packets, trace weight and window seminorms. They are independent of the scales, the common point and $L\ge1$. There is no assertion of uniformity in the orders. Only powers of the direction selected on this patch are asserted.

\sub{Proof. Scaled product estimates}
Say $f$ has bound $B$ through order $p$ if every $P_D^j\partial_z^\alpha f$ of total order at most $p$ is bounded by a constant times $B$. These are commuting derivatives since $T$ is a constant translation on each patch. The product rule multiplies bounds. If $f$ has bound $B>0$ and $|f|\gtrsim B$, its reciprocal has bound $B^{-1}$ by differentiating $f(1/f)=1$ inductively. No derivative of $B$ occurs. In particular, if $U\ge1$ has bound $U$, the chain rule and the packet estimate in F give the bound
\[
 U^{-1}(1+\operatorname{arcosh} U)^{-J}
\]
for the packet at distance $\operatorname{arcosh}U$. Each term with outer derivative of order $j$ contains $j$ derivatives of $U$ counted as factors, canceling $U^{-j}$.

The variables $X/\ell$ and $p_j=P+X_j/\ell^2$ have bounded scaled derivatives since $D\lesssim\ell$. The heights, their reciprocals and the center corrections of F therefore have bound one. For the selected leg set $R_j=(1+t^2+|Y_j|^2)^{1/2}$. Its main displacement has first scaled derivative $O(D)=O(R_j)$ by selection, including on the bounded shell. All higher derivatives vanish. For the other legs $Y_j$ is constant along $T$. Thus $Y_j+d_j$ has bound $R_j$ on every leg.

\clearpage\marksection{M.2}{M.2 From packet bounds to iterated adjoints}\sect{M.2 \quad From packet bounds to iterated adjoints}
The numerator $y_j^2+t^2+|Y_j+d_j|^2$ is comparable to $R_j^2$ and has that bound at every fixed order. The lower bound uses bounded $d_j$ and $y_j$ bounded below. Its distance cosine consequently has bound equal to itself. This gives $K_t(Y_j)$ with arbitrary distance decay. For the fourth leg put $x=P+\ell^{-2}Z_0$ and $h=t/\ell^2$. Its numerator $1+h^2+|x|^2$ has its own bound since $P_D x=O(D/\ell^2)$ and higher derivatives vanish. Its packet contributes at most $C h$ with arbitrary distance decay. The first and fourth distances have sum at least $2\log\ell-O(1)$ by the height ratios. Their weights supply $\mathcal W_J(\ell)$.

Smooth shell and leg cutoffs have bound one: a nonconstant leg transition occurs only where $|Y_j|\asymp D$. The group logarithm is $2\log\ell$ plus the logarithm of a normalized squared norm bounded above and away from zero. Its positive-order scaled derivatives are bounded, and division by $L\ge1$ in the cutoff preserves this. The dual window uses the normalized rows in H, and the chart densities are smooth on compact parameter sets. Finally $\ell T\psi$ differentiates the smooth phase in the $X/\ell$ coordinates with constant coefficients. The direction gap in F gives bound one for $c$ by the reciprocal rule. This proves the required initial bounds on $A,c$.

Put $A_n=D^n\mathcal L^n A$. Then $A_{n+1}=-P_D(cA_n)$. If $A,c$ have their respective bounds through $p+n$, iterating the product rule gives bound $B_0$ for $A_n$ through $p$. Taking $p=k+|\beta|$ proves (M1). In particular the number of initial derivatives needed here is finite at each specified order.

\sub{Integrated consequence}
Use $n=N$ on $u_D>1$ and zero otherwise. After multiplication by $b^{2n}$ the gain is bounded by $2^N(1+u_D)^{-N}$. The supremum in $z$ can be taken before integration since $B_0$ does not depend on $z$. By G,
\[
 \int B_0\,d^2 Z_0\,dt/t^3\le
 (\pi/4)\ell^{-2}\mathcal W_J(\ell).
\]
A temporary cutoff as in G has bound one and its positive derivatives vanish pointwise as its radius increases. Dominated convergence therefore removes it after the adjoints. This establishes the mixed bound used in Supplement (L1) within the specified charts. It does not verify the exterior partition or the normalization of the reconstructed kernel.

\clearpage\marksection{G}{G Angular estimates with finite truncation}\sect{G \quad Angular estimates with finite truncation}
The horizontal adjoint is $b^2[-T(\,\cdot\,/(i\ell sT\psi))]$. Apply it $N$ times if $D_0>b^2$ and zero times otherwise. The determinant angle is independent of $v,X,Z_0$. By F the resulting gain is bounded by a constant times $(1+D_0/b^2)^{-N}$. A temporary smooth $Z_0$ cutoff of radius at least $D_0$ has the same derivative cost. To remove it, use
\[
 \int\prod K_t(Y_j)\dd^2Z_0\le\frac{\pi t^3}{2(1+t^2)^2},
 \qquad \int_0^\infty\frac{t\,dt}{(1+t^2)^2}=\tfrac12 .
\]
The first inequality is H\"older with three equal exponents. This proves the amplitude bound of Section 3.

\sub{Normalized derivatives}
Remove $e^{imsh(\theta)}(2\pi/(ms))^{13}$ from the stationary integral in $v$. In local Morse coordinates the quadratic form is independent of $s,\theta$. To see uniformity, write the phase minus its critical value as $x^tH(x,\theta)x/2$ by Taylor's formula. After a base linear change set $J=\operatorname{diag}(I_{13},-I_{13})$. Near the base, $B=(JH)^{1/2}$ is defined by its convergent series at the identity, $B^tJ=JB$ and $B^tJB=H$. The change $x\mapsto Bx$ and its inverse have bounded fixed derivatives after shrinking the patch.

Two radial derivatives of the Gaussian multiplier minus one cost at most $C m^{-1}(|\xi|^2+|\xi|^4)$, also valid for zero and one derivative. Angular derivatives hit the transformed amplitude. The squared integrability test in dimension 26 has radial exponent $25+8-36=-3$ using 18 Sobolev derivatives. On the complementary patch 20 integrations in $v$ absorb the factor $m^{13+3+2}$. Bounded $m$ with $ms<1$ are covered by direct estimates. This yields the normalized bound $O(M_N)$ through three angular and two radial derivatives. If $a_*=0$, the weight is unchanged by the horizontal operations and its value at $v_*$ is $O(D_0/\ell)$. No smallness is required of its derivatives. The normalized bound becomes $O(m^{-1}M_{N-1})$.

\sub{The nonreal complementary angles}
For fixed $\beta=\arg\gamma\notin\pi\mathbb Z$, take the inner angular interval small enough that $|\sin(3\theta-\beta)|$ stays positive. Outside it, still on the local patch, if $|X|/\ell$ is bounded below, horizontal integration gains $O_\gamma(m^{-1})$ per step. Otherwise near $v=0$ the phase $\psi$ is bounded away from zero and one integrates in $s$; off that neighborhood use the $v$ gradient. Choose the $X$ threshold last so that $v_*$ lies inside the chosen neighborhood and the phase bound holds there. Smooth partitions are independent of the Fourier mode. With 24 steps the crude horizontal volume $O(\ell^4)$ cancels the two factors $\ell^{-2}$ and leaves $\W_J(\ell)m^{-9/2}$.
\clearpage\marksection{H}{H The four local replacements}\sect{H \quad The four local replacements}
Keep the same smooth dyadic shell and the same leg selection throughout. First use (4) after horizontal integration by parts. Compare with the leading term integrated by parts in its own critical phase. For $n=8$ the operator difference is
\[
 \mathcal S\mathcal L^n-\mathcal L_*^n\mathcal S
 =\sum_{j=0}^{n-1}\mathcal L_*^j(\mathcal S\mathcal L-\mathcal L_*\mathcal S)
 \mathcal L^{n-1-j}.
\]
Here $c=(i\ell sT\psi)^{-1}$ and $\mathcal E$ evaluates at $(v_*,0)$. Since $\psi_v=0$ there, the evaluated phase derivative equals the derivative of the critical phase. Derivatives of $v_*$ and the smooth leading density $H_*$ of order $k\ge1$ cost $O(\ell^{-k})$. Thus each term has at least one $\ell^{-1}$ and the other $n-1$ derivatives cost $D_0^{-1}$ each by F. Multiplication by $b^{2n}$ gives $m^{-1}u_D^{1-n}$. The normalized error in (4) costs $m^{-1}u_D^{-n}$. For $u_D\le1$ there is only the latter error with $n=0$.

\sub{Smooth displacement}
Freeze the oscillatory exponential and the exact fourth leg. In the remaining smooth coefficients replace $(X/\ell,1/\ell)$ by $\tau(X/\ell,1/\ell)$ for $0\le\tau\le1$, keeping $Y_j$ fixed in the formula. At $\tau=0$ the height is $H_P$ and $d_j=-H_P\overline{a_j^0P}/a_j^0$. Sum auxiliary position shells back to one before freezing. Group windows equal one here since the log norms are $O(\log r)$ and $L\ge r$. The normalized dual rows have the form
\[
 W_c(P^2,-2P,1)+\ell^{-1}W_b(-P,1,0)+\ell^{-2}W_a(1,0,0),
\]
where the $W$ entries are those of the row before the inverse basis change, with $m$ removed. The third component stays comparable in modulus to $s$ throughout interpolation. Thus all dual-window derivatives stay on a common positive annulus.

A single $\tau$ derivative costs $D_0/\ell$ even after $k$ horizontal derivatives, relative to the bound in F. Indeed the new coefficient derivatives cost $(D_0/\ell)D_0^{-k}$ by the chain rule, and $\ell^{-k}\le(D_0/\ell)D_0^{-k}$ for $k\ge1$. Height denominators stay positive. In a selected numerator the main difference is unchanged by $\tau$, so differentiating its correction costs at most this factor times the numerator. Integrate the derivative in $\tau$ and apply the same horizontal adjoints to the difference. This gives the second line of Section 5 without using a derivative bound on the leading oscillatory exponential.
\clearpage\marksection{H.1}{H.1 Fourth leg, phase and tails}\sect{H.1 \quad Fourth leg, phase and tails}
Put $\rho=\ell^{-2}$, $h=\rho t$, $H(x)=1+|x|^2$ in this paragraph. The fourth-leg difference is
\[
 E_4=f_{v_4}\!\left(\operatorname{arcosh}\frac{H(P+\rho Z_0)+h^2}{2h}\right)
 -\frac{2h}{H(P)}G(\log(H(P)/h)).
\]
For $h\le1/2$ the distance at $x$ differs from $\log(H(x)/h)$ by $O(h^2)$ uniformly in $x$, by the quadratic formula for its exponential. The reciprocal hyperbolic sine differs from $2h/H(x)$ by $O(h^3)$. The horizontal gradient of the approximation is $O(h)$. For $h\ge1/2$ boundedness suffices. Thus $|E_4|\lesssim h^3+\rho h|Z_0|$. When $T$ moves $Z_0$, the first leg was selected, so $|Z_0|\gtrsim D_0$. For $j\ge1$, $|T^jE_4|\lesssim_j \rho^jh\lesssim_j D_0^{-j}\rho h|Z_0|$ since $\rho D_0\lesssim1$. Other directions give zero.

After differentiation retain $(1+|\log t|)^{-2}$ from a packet. The integral of $|Z_0|\prod K_t(Y_j)$ in $Z_0$ is $O(t^3(1+t^2)^{-3/2})$ by the supremum of $|Z_0|K_t(Z_0)$ and two $L^2$ norms. Together with Appendix G this bounds the error, before the horizontal gain, by
\[
 C\int_0^\infty\frac{\rho^3t^3/(1+t^2)^2+\rho^2t/(1+t^2)^{3/2}}
 {(1+|\log t|)^2}\dd t=O(\rho^2).
\]
The common bound already includes one $\rho$. This leaves $m\rho=r^{-1}b^{-3}$ after extracting $u_D^4$.

For the phase replacement let $E=h_0-h_1$ be the exact critical phase at angle zero minus its linear part from E. Taylor's formula gives $|T^k E|\lesssim(D_0/\ell)^2D_0^{-k}$. Use $i\lambda E\int_0^1 e^{i\lambda(h_1+\tau E)}d\tau$ for the exponential difference. The normalized gradient changes by $O(D_0/\ell)$, so the adjoints are uniform and retain $m(D_0/\ell)^2$.

For the original integral and the linear model separately, the tail costs $\W_J(\ell)m\sum_{u_D>m^{1/3}}u_D^{-4}\lesssim\W_J(\ell)m^{-1/3}$. For the model the fourth leg is independent of $Z_0$ and the horizontal gradient is constant. Outside the central $b$ range, 24 horizontal steps for the original integral bound the shell sum by $\W_J(\ell)rb^{39}$ for $b<1$ and $\W_J(\ell)r/b$ for $1\le b\le r$. Integrating below $r^{-1/24}$ and above $r/B$ gives the bounds in Section 5, using the direct volume estimate for $b>r$.
\clearpage\marksection{P}{P Comparing the four successive integrals}\sect{P \quad Comparing the four successive integrals}
\sub{Proposition P.1 (local error comparison)}
Assume (4), the smooth chart and direction bounds of D--F and M, and the packet bounds of A. Fix real $\gamma\ne0$, $Q=\infty$, $L\ge r$. In the central $b$ range of Section 5 one may use the larger set of dyadic labels
\[
 D=D_0\le c_0\ell,\qquad u=D/b^2\le c_0 m
\]
for a sufficiently small fixed $c_0>0$ and sufficiently large $r$. All four bounds of Section 5 still hold there. For each of the original and linearized integrals the omitted horizontal shells cost $O_{J,c_0}(\mathcal W_J(\ell)m^{-3})$ per $db/b$. This is a bound on the omitted shells only.

Keep the same smooth shell functions on both sides and split their labels, without differentiating a sharp spatial boundary. On their support $|X|\le C D$. Choose $c_0$ after the support constant, the stationary neighborhood and the direction gaps have been fixed. Since $m\ge B=1+\log r$, $\ell\ge r^{23/24}$, the critical point and the entire interpolation to the base point stay in the inner charts. The position and direction windows there equal one at the critical point. Sum auxiliary scale partitions before evaluation, keeping the rotation weights in the smooth density. Group cutoffs are one on this compact normalized patch for large $r$.

Write $I_0$ for the oscillatory shell integral. Define $I_1$ by the leading evaluation in (4), $I_2$ by additionally freezing the smooth factors indicated in H, $I_3$ by replacing the fourth packet as in H.1, and $I_4$ by replacing the critical phase by its linear part. In particular $I_2$ still contains the exact fourth packet and $I_3$ still contains the exact critical phase. The external scale after (4), the packet integration and horizontal volume is
\[
 \ell^{-4}m^{39/2-29/2}D^4=mu^4 .
\]
On each selected patch put $P_D=DT$ as in M and $\epsilon=D/\ell=u/m$. A factor with its first eight scaled derivatives bounded by $A$ retains that bound up to constants after the scaled product rules. For $u>1$ each horizontal adjoint contributes $b^2/D=u^{-1}$ when the normalized phase derivative has a fixed gap. Use no adjoints for $u\le1$.

\clearpage\marksection{P.2}{P.2 Evaluation and freezing of smooth factors}\sect{P.2 \quad Evaluation and freezing of smooth factors}
\sub{From $I_0$ to $I_1$}
Apply the horizontal operations before (4). Lemma M.1 supplies the 24 derivatives of the new amplitude in the stationary and angle variables, from at most 32 derivatives of the initial amplitude and reciprocal in these and horizontal directions combined. This count concerns the smooth amplitude and reciprocal only. The angular cusp stays outside the adjoints. Since $s$ lies in a fixed positive annulus, the relative stationary remainder is $O(m^{-1}\chi)$ against the common majorant, where $\chi=\min(1,u^{-8})$.

For the leading term compare the two orders of operation. Defining $\mathcal E$ and $\mathcal S$ as in Section 5, the chain rule gives
\[
 D(\mathcal S\mathcal L-\mathcal L_*\mathcal S)A
 =(P_D H_*)\mathcal E(cA)
 +H_*(P_Dv_*)\cdot\mathcal E\nabla_v(cA).
\]
The sign is positive in both terms because $\mathcal L_*=-T(c_*\,\cdot\,)$. Every positive scaled derivative of $v_*$ or $H_*$ costs $O(\epsilon)$ by smooth dependence on $X/\ell$. The remaining scaled operations in the telescope in H preserve this factor by the product rule, including derivatives of a composed evaluation. Thus the additional relative cost is $O(\epsilon u^{-8})$ for $u>1$, zero otherwise. Multiplying by $mu^4$ gives the first line of Section 5.

\sub{From $I_1$ to $I_2$}
In the interpolation of H, the scaled derivatives of a single interpolation derivative of the smooth arguments are $O(\epsilon)$ since $D\ge1$. The unscaled main displacements $Y_j$ do not change in the interpolation. For the distance numerator of M, one interpolation derivative therefore costs at most $C\epsilon R_j^2$, also after any of the first eight scaled derivatives. The reciprocal and packet chain rules in M retain $\epsilon$ and the distance weights. The first height remains bounded above and below. Along with the unchanged fourth leg it gives $\mathcal W_J(\ell)$ throughout. The exact critical phase stays outside this differentiation. Integrate in the interpolation parameter and use its fixed phase adjoints. The resulting bound is $O_J(\mathcal W_J(\ell)\chi u^5)$.

\clearpage\marksection{P.3}{P.3 Fourth packet, phase and summation}\sect{P.3 \quad Fourth packet, phase and summation}
\sub{From $I_2$ to $I_3$}
Use H.1 with $\rho=\ell^{-2}$. Only the first-leg direction moves $Z_0$, and only where $|Z_0|\gtrsim D$. This gives the bound $h^3+\rho h|Z_0|$ through eight scaled derivatives. A first packet supplies $(1+|\log t|)^{-2}$ since its height is fixed in a positive compact interval. By H.1 the two resulting height integrands before this logarithmic factor are bounded for $t\le1$ by $C(\rho^3t^3+\rho^2t)$ and for $t\ge1$ by $C(\rho^3/t+\rho^2/t^2)$. The logarithmic factor is essential for the first term at infinity. The integral is $O(\rho^2)$, replacing one $\rho$ already counted. Thus the error is $O(m\rho\chi u^4)$. Its shell sum costs $O(r^{-1}b^{-3}\min(1,b^8))$ and the integral of $b^{-3}\min(1,b^8)$ over $db/b$ is $1/5+1/3$.

\sub{From $I_3$ to $I_4$}
Write $E=h_0-h_1$ as in H.1. Through order eight, $P_D^j E=O(\epsilon^2)$ by Taylor's theorem, with order zero included. The normalized gradient perturbation $\ell T E$ and its scaled derivatives are $O(\epsilon)$. Decrease $c_0$ so that this perturbation is smaller than half the linear direction gap. Every interpolated phase then admits the same adjoint estimates. The integral formula in H.1 keeps $msE$ as an amplitude with scaled cost $O(m\epsilon^2)$ even when $m\epsilon^2$ is large. The model fourth packet supplies logarithmic decay together with the first since $|\log t|+|\log(H_P\ell^2/t)|\ge2\log\ell$. This gives $O_J(\mathcal W_J(\ell)\chi u^6)$.

\sub{Summing}
For $u>c_0m>1$ use eight horizontal operations on each integral $I_0,I_4$ separately, using (4) for $I_0$. The linear model needs no restriction on $D/\ell$ since the phase gradient is constant and the fourth factor independent of $Z_0$. The sum is $O_J(\mathcal W_J(\ell)m(c_0m)^{-4})$. Integrating gives $O_{J,c_0}(B^{-J-3})$. The four interior bounds sum to $O_J(B^{1-J}+r^{-1})$ as in Section 5. No coefficient of the transformed kernel is determined by this comparison.
\clearpage\marksection{I}{I From the horizontal transform to the kernel}\sect{I \quad From the horizontal transform to the kernel}
For $x=(X,y)$ put $b_{x,p}(\xi)=(y/(y^2+|\xi-X|^2))^{1+ip}$. Its squared plane norm is $\pi$. The inner product of $b_{x,p}$ with $b_{x',p}$ divided by $\pi$ is the spherical function $\sin(pd)/(p\sinh d)$ at their distance $d$. Indeed translations, rotations, dilations and simultaneous inversion preserve the pairing. Under inversion the two absolute factors give $|\xi|^4$, canceling the area Jacobian. Move the geodesic to a vertical line and the heights to $1,e^d$. Polar integration with $v=(|\xi|^2+e^{2d})/(|\xi|^2+1)$ gives
\[
 \frac{e^{(1-ip)d}}{e^{2d}-1}\int_1^{e^{2d}}v^{ip-1}\dd v
 =\frac{\sin(pd)}{p\sinh d}.
\]
With no prefactor in the plane Fourier transform, the Laplace integral for the denominator and the plane Gaussian give, for $k>0$,
\[
 \widehat b_{(0,y),p}(k)=
 \frac{\pi y^{1+ip}}{\Gamma(1+ip)}\int_0^\infty
 u^{ip-1}e^{-y^2u-k^2/(4u)}\dd u
 =\frac{2\pi y(k/2)^{ip}}{\Gamma(1+ip)}K_{ip}(ky).
\]
First increase the real part of the exponent by a positive parameter and pass to zero in $L^2$ and locally uniformly for $k>0$ in the integral. The cross product cancels the phase. Integrating against $w$ yields $ytC(ky,kt)$ by Section 2. This identity first holds distributionally and then pointwise at positive frequencies by continuity.

At fixed height the plane integral of the absolute packet is $2\pi yt\int_{|\log(t/y)|}^\infty |f_w(d)|\sinh d\,dd<\infty$. Cut height to a compact interval. The change to $X_j+d_j-Z_0$ has real Jacobian of modulus one and leaves the phase unchanged since $\sum a_j^0=\sum a_j^0d_j=0$. The three frequencies all have length $k=s/(H_Pb^2)$. The horizontal tails in H.1 are uniform in the height cutoff; each fixed shell has the integrable majorant in G. Thus the transformed expression and the shell sum have the same limit as the height interval expands.

Substitute $t=H_Pb^2e^v$. The fourth packet contributes $2\ell^{-2}tG(2\log r-v)/H_P$. Removing the factor 2 counted in Section 5 leaves
\[
 \ell^{-4}m^5H_P^{-7}s^4(H_Pt)^3/t
 =rH_P^{-2}s^4b^{-5}e^{2v}.
\]
After integration in $v$, the absolute bound on a positive $s$ annulus is $O(rb^{-5}K_0(s/b^2)^3)$ per $db/b$. The integral representation of $K_0$ gives exponential decay at infinity and logarithmic growth at zero. This yields rapid decay below $r^{-1/24}$ and $O(r^{-4}B^8)$ above $r/B$ for large $r$.
\clearpage\marksection{I.1}{I.1 Counting directions without chart multiplicity}\sect{I.1 \quad Counting directions without chart multiplicity}
The base value of the third component in the normalized dual row of H is $-i\sigma s a_j^0/3$. Set $u=e^{i\alpha/2}(1,P)^t/\sqrt{H_P}$. The leading physical dual row divided by $s$ is then the $j$th row of $\sigma\mathcal V_\epsilon(u)^\dagger$ in Section 2. In particular,
\[
 \|\mathcal V_\epsilon(u)\|_F^2=(1+2|u_1u_2|^2)/3\in[1/3,1/2].
\]
For a chart rotation $g\in SU(2)$ let $U_g$ be its coefficient action on the position columns by conjugation. With $n(v)=(v_1^2,v_1v_2,v_2^2)^t$ and $l(u)=(u_2^2,-2u_1u_2,u_1^2)$, the column $n(v)$ represents $iv(-v_2,v_1)$, so $U_g n(v)=n(gv)$. Since $l(u)n(v)=\det[u,v]^2$ and the columns $n(v)$ span $\C^3$,
\[
 l(gu)U_g=l(u),\qquad U_g^\dagger\mathcal V_\epsilon(gu)=\mathcal V_\epsilon(u).
\]
This is the required pullback for the real trace pairing. No unitarity of the coefficient matrix in the unweighted Euclidean norm is needed. Its determinant is one.

Write $u=(e^{i\xi}\cos t,e^{i\eta}\sin t)$ under probability measure on $S^3$. The squared modulus of the second component is uniform on $[0,1]$ and the phases are independent uniform angles. Hence $P=u_2/u_1$ and $\alpha=2\xi$ modulo $2\pi$ have law
\[
 \frac{d^2P\,d\alpha}{2\pi^2(1+|P|^2)^2}.
\]
The base chart weights in A depend only on the common projective direction, since the limiting position columns are scalar multiples of $(1,P,P^2)^t$. They sum to one. The points $u$ and $-u$ yield the same direction; their multiplicity is already accounted for in the probability law. Each family therefore contributes the mass $2\pi^2$ in Section 2. The two values of $\sigma$ contribute equally by evenness of the dual window and radial symmetry of the plane transforms. Their factor two is in $C_\gamma$.

\sub{A check with a nonsymmetric window}
Take a smooth nonnegative nonzero $\chi$ supported in a compact subset of $(0,\infty)$ and the annular test $\varphi(Z)=\chi(\|Z\|_F^2)\|Z_{:,2}-\omega^{-1}Z_{:,1}\|^2$. This is even. On the positive family the second column equals $\omega^{-1}$ times the first, so the test vanishes. On the negative family the value at $s\mathcal V_-(u)$ is $\chi(s^2\|\mathcal V_-(u)\|_F^2)s^2\|\mathcal V_-(u)\|_F^2$. Thus the direction average can distinguish the two families. Doubling a single family would give the wrong result.
\clearpage\marksection{W.3}{W.3 Which height limit is justified}\sect{W.3 \quad Which height limit is justified}
Consider the frozen linear model of I for fixed $s,b,r,P$ with $s$ on a positive compact annulus. Let $J_D(t)$ denote its integral over the horizontal variables on shell $D$, including the height density in $dt$ and all frozen factors. Use smooth dyadic functions of $D_X$ as in U.3. Any bounded height multiplier of modulus at most one may be inserted. We claim
\[
 \sum_D\int_0^\infty |J_D(t)|\,dt<\infty .
\]
Here the absolute value is taken after horizontal integration on each shell.

Indeed the constant projected gradient of the linear phase permits eight integrations for $u_D=D/b^2>1$. The model fourth packet is independent of $Z_0$. The three frozen displacements and the shell cutoffs obey the selected derivative estimates of U.3 for all $D$, since their height and center corrections are constant. In particular the only moving displacement on a large shell has size comparable from below to $D$ before the bounded correction. The first and fourth packets provide the logarithmic weight as in P.3. At each height, the three plane majorants integrate in $Z_0$ to at most $\pi t^3/[2(1+t^2)^2]$ by G. Including the fourth factor proportional to $t$, the density $t^{-3}$, and the shell volume gives
\[
 |J_D(t)|\lesssim_J m\W_J(\ell)\,
 u_D^4\min(1,u_D^{-8})\,\frac{t}{(1+t^2)^2}
\]
in the central range of Section 5. A smooth cutoff in $Z_0$ with radius at least $D$ justifies the operations as in G. The dyadic sum is bounded uniformly in $b$. For $0<a<1<A$ the omitted height mass is bounded by the same summed prefactor times $(a^2+A^{-2})/2$.

At each fixed $t$, the absolute integral over all three displacements is finite by the absolute plane integral in I. The affine substitution of I has real Jacobian of modulus one. The two cancellations in R.2 remove the translation phase. Thus the shell sum at this $t$ equals the product of three transforms times the remaining factors. The displayed mixed bound permits summation and height integration in either order and dominated removal of any uniformly bounded height windows tending pointwise to one. This proof does not assert absolute integrability before horizontal cancellation over the whole height range.

\clearpage\marksection{R}{R Normalization from the coefficient measures}\sect{R \quad Normalization from the coefficient measures}
\sub{One family and one dual sign}
We track the leading term of P for a real nonzero multiplier. All complex coordinate measures are products of real and imaginary Lebesgue measures. In each position column the Jacobians through $(A,B,q)$ cancel as in A, and the three pullback factors equal one at $q_j=0$. Set $H=1+|P|^2$. At fixed $P$, polar coordinates for $A_1$ give $(\ell/H)^2\,db\,d\alpha/b$. The two independent complex log ratios give $(\ell/H)^4$. With $X_2,X_3$ the position factor is therefore $\ell^{-2}H^{-6}$ against $db/b$ and the remaining coordinate measures. The dependence of $\ell$ on $P,A_1$ does not change the triangular determinant. At the common point the real Jacobian $\ell^{-6}$ cancels the scaling of inverse height cubed.

For the dual differential at fixed positions take the scalar direction $I$, the diagonal matrices $\operatorname{diag}(1,0,-1)$ and $\operatorname{diag}(0,1,-1)$ and the six off-diagonal matrix units. The scalar differential is $ds/s+i\,d\theta$. At the base point right multiplication by $U^{-1}S(P,\ell)^{-1}$ acts on three rows, giving absolute complex determinant $|D_*|^{-3}$. The diagonal basis determinant has modulus three. Squaring the complex determinant and restoring the common scale gives
\[
 9|D_*|^{-6}m^{18}s^{17}\,ds\,d\theta\,dY.
\]
Conjugate transpose preserves real volume. The multiplier supplies $|\gamma|^{1/2}|D_*|^{-1/2}(ms)^{3/2}$ times the cusp. Formula (4) contributes $(ms)^{-29/2}$ and a signed coefficient. Thus the remaining powers are $m^5s^4$. The scalar before the fourth packet, the dual sign sum and the directional integration is
\[
 - (2\pi)^{13-9}\,9 |D_*|^{-13/2}
 \frac{30375}{6}\,\frac{\sqrt{\pi/2}}{3}\,|\gamma|^{1/2}.
\]
Here $|h'(0)|=3$ at the base point. The two angular half-axes are already included. The paired Hessian signature contributes no additional sign.

\clearpage\marksection{R.2}{R.2 Plane transform, height and signs}\sect{R.2 \quad Plane transform, height and signs}
Each spherical function in I is a plane correlation divided by $\pi$. With the forward transform using no scalar prefactor, the correlation transforms into the product of two plane transforms, one conjugated. The scalar is $(2\pi)^2/\pi=4\pi$ for each leg, already contained in $C$. No plane inversion is needed after the change from $(Z_0,X_2,X_3)$ to the three displacements. Its complex linear part has determinant of modulus one. At the frozen values,
\[
 \sum_j a_j^0 d_j=-H\overline P\sum_j\overline{a_j^0}=0,
 \qquad \sum_j a_j^0=0.
\]
Thus translations leave no residual phase. The length of each frequency is $ms/(\ell H)=s/(Hb^2)$.

The leading fourth packet gives $2\ell^{-2}t/H$ times $G(\log(H\ell^2/t))$. With $t=Hb^2e^v$, $dt/t^3=dv/t^2$ and $S=r^2$, the argument becomes $\log S-v$. Keeping the two from the fourth packet outside the next identity gives
\[
 \ell^{-2}H^{-6}m^5s^4
 \frac{\ell^{-2}t}{H}\frac{(Ht)^3}{t^2}
 =r b^{-5}e^{2v}H^{-2}s^4.
\]
The measure $H^{-2}d^2P\,d\alpha$ has mass $2\pi^2$ since the plane integral is $\pi$. Appendix I.1 identifies its normalized pushforward. In particular the map from the spinor angle to twice that angle preserves uniform probability. The two ordered families are summed inside $M_\varphi$. The two dual signs contribute equally for an even window. Their factor two and the fourth packet's factor two give
\[
 4\cdot9\cdot\frac{30375}{6}\cdot\frac13
 (3\sqrt3)^{-13/2}=250\,3^{-19/4}.
\]
This gives precisely $-C_\gamma\sqrt S(K_\varphi*G)(\log S)$ before multiplication by $a_*$. For $|\gamma|=1$, $C_1=2644.80380297143\ldots$. This computation checks the normalization conditional on the reductions to the leading integral. It does not independently establish the asymptotic estimates.

\clearpage\marksection{Y}{Y Annular estimates in proof order}\sect{Y \quad Annular estimates in proof order}
\sub{Proposition Y.1}
In the coordinates of Section 1 the estimates numbered 2 and 3 in Section 2.1 follow from the constructions in the main paper. We give the order of the choices, justify the integrations at the angular singularity by excision, and work out the sums. This argument does not use either global limit or the supplement.

\sub{Charts and order of choices}
Use the model of positive Hermitian matrices of determinant one with $g$ acting by $B\mapsto gBg^\dagger$. The point $o$ is $I$. The first diagonal entry is inverse height and the lower left entry divided by the first diagonal entry is the horizontal coordinate. Thus A applies in every chosen rotation, and $SU(2)$ fixes $o$. All coefficient norms and windows refer to this frame. If the base point is changed, the frame must be chosen anew. No invariance under changing only $o$ in a fixed frame is used.

Fix $\beta=\arg\gamma$ and remove the constant $|\gamma|^{1/2}$. Choose a smooth weight $e$ supported inside the trace polydisc with $e=1$ in a neighborhood of $\tau_*$. Work with
\[
 a=a^\circ+a_*e,\qquad a^\circ(\tau_*)=0 .
\]
In B take the position neighborhood small enough that $e=1$ on it. Require the uniform inverse bounds in D, the Morse neighborhoods of E and G, and the three projection bounds of U.3. These are open conditions at the base configurations by the nonzero Hessian and the three nonzero horizontal coefficients. Uniform choices follow by compactness of the bounded external parameters and the two finite sign choices.

For nonreal $\gamma$ shrink both windows so that the entire retained chart satisfies $|3\theta|<\operatorname{dist}(\beta,\pi\mathbb Z)/2$. Indeed the scalar argument in D is the argument from the normalized matrix logarithm minus $\arg(\det U/D_*)/3$. Both summands tend uniformly to zero with the window widths. For real $\gamma$ retain only the cusp at zero. In either case $|h'|$ is bounded below. Make these choices before fixing the exterior gap. B and O identify the exact limiting configurations for every such fixed neighborhood. D has its own positive gap on the rest of the directional annulus. This avoids a uniformity claim as $\beta$ approaches the real case.

\clearpage\marksection{Y.2}{Y.2 Excision and exterior summation}\sect{Y.2 \quad Excision and exterior summation}
\sub{A direct check for the nonsmooth symbol}
Begin at finite group cutoff. The first integration of C uses absolute continuity along determinant lines, before any frequency partition. The derivative is locally integrable by C. After splitting into shells, write $P$ for the normalized complex determinant including the fixed phase as in N.2. Insert a factor $\chi(\Re P/\epsilon)$, zero on $[-1,1]$ and one outside $[-2,2]$ in its scalar argument. This factor is inserted after the first integration. On its support both the finite and complete symbols are smooth.

For any selected field $F$ of N or D, $F\Re P=a_F\Re P$ with $a_F$ real, having bounded derivatives of each order needed along that field. For the first exterior $a_F$ is zero or one. For the second it is $\tr A$ in D. Every positive field derivative of the cutoff is a bounded sum of terms supported on $\epsilon\le|\Re P|\le2\epsilon$, since the factors are $u^j\chi^{(j)}(u)$ with $u=\Re P/\epsilon$ and $j\ge1$. On the smooth set, homogeneity gives exactly the transport rules of N.3 and D. In particular no second transverse derivative is introduced.

Apply 24 adjoints on high shells. Terms with a differentiated excision factor vanish in the limit on each fixed shell by dominated convergence. For the differentiated symbol the integrable bound is a constant times $A_0|\Re P|^{-1/2}$, with box integral bounded by C. In fact the integral on the strip is at most $C A_0 H_0^{-1}\sqrt\epsilon$ by the density estimate of C. For the window term use C.1, and for D use the bounded symbol on a compact annulus. The zero set has measure zero by the polynomial density argument or by Fubini for a nonzero real polynomial. The enlarged patch bounds of J and N are unchanged.

\sub{Removing the auxiliary cutoffs}
The summable weights are $N^{-11/2}$ and $N^{-9/2}$ above one, and a lowest ball or $N^{39/2}$ below. The estimates hold independently of $\epsilon$. The position majorant in A.1 absorbs every fixed logarithmic moment. Since $S\lesssim E\max(1,N)$, N.3 yields $O_K(\W_K(S))$ for the combined exterior, uniformly in $Q,L$. At fixed $S$ the original compact dual integral passes to $L=\infty$ by A.1. Thus the excision and summation require no transverse smoothness of the limiting cusp.

\clearpage\marksection{Y.3}{Y.3 Uniform convergence annuli}\sect{Y.3 \quad Uniform convergence annuli}
\sub{Putting the patches together}
On the resonant part one can sum the auxiliary dual shells before the change to $s$ since $\nu$ is homogeneous of degree zero. The angular and radial partitions are independent of the Fourier mode. On the all-large charts the position shell labels overlap a bounded number of times. Their sum on each column equals one above the fixed transition, and elsewhere is a smooth radial factor with bounded normalized derivatives. Retain these factors until freezing. The rotation weights of A are common to the all-large labels. The inverse coordinate map in D is single valued on each sign chart by the small logarithm. In particular the integration in $s$ has fixed compact support away from zero. No shell multiplicity enters the leading density.

Put $r=\sqrt S$, $D=D_0$, $u=D/b^2$. For $m\ge1$, extract the stationary factor $m^{-13}$ and the exponential with phase $msh(\theta)$. The remaining amplitude, through three angular and two radial derivatives, is bounded as in G by $M_N$ after integration of the common majorant. For $a^\circ$ the bound improves to $m^{-1}M_{N-1}$: the horizontal field does not act on $q$, evaluation costs $O(D/\ell)$, and the normalized Gaussian error costs $O(m^{-1})$. The same evaluation bound persists under the indicated derivatives because $v_*$ is independent of $s,\theta$.

For modes $|k|\le cm$ choose $6c<\inf |sh'|/2$. Three angular integrations give $O(m^{-3})$ after the coefficient sum. For the rest two radial operations give the integrable angular bound $(1+m|h|)^{-2}$ of mass $O(m^{-1})$. The high coefficients have total absolute mass $O(m^{-1/2})$. In the nonreal case their phased sum is $O_\gamma(m^{-3/2})$ by monotonicity of $|d_k|$ and the geometric sum bound $1/|\sin(3\theta-\beta)|$. The radial integral is common to all these modes. This works for every partial sum, including an empty tail.

Thus either $a=a^\circ$ or nonreal $\gamma$ gives at $N=9$
\[
 C_J\W_J(rb)b^{-8}D^4(1+u)^{-8},
 \qquad \ell^{-4}m^{39/2-13-5/2}=b^{-8}.
\]
Summation as in Section 4 costs $O_J(r^{-4}+(1+\log r)^{1-J})$. For $m<1$ integrate $m^{39/2}$ against $dm/m$ with $\ell\ge r^2$. Together with Y.2 this proves estimate 2.

\clearpage\marksection{Y.4}{Y.4 Signed annuli for one weight}\sect{Y.4 \quad Signed annuli for one weight}
\sub{Complete symbol}
It remains to evaluate $e$ for real $\gamma$. Put $B=1+\log r$. Without the extra gain of Y.3 the stationary and angular bound with 24 horizontal operations costs
\[
 C_J\W_J(rb)\ell^{-4}m^5\sum_D D^4(1+D/b^2)^{-24}
 \lesssim_J \W_J(rb)r
 \begin{cases} b^{39},& b<1,\\ b^{-1},&1\le b\le r.\end{cases}
\]
Below $r^{-1/24}$ this integrates to $O(r^{-5/8})$. Above $r/B$ up to $r$ it costs $O_J(B^{1-J})$. For $b>r$ use Y.3's direct small-$m$ estimate. No leading coefficient is extracted in these tails.

On the central interval, $\ell\ge r^{23/24}$ and $\ell\le r^2/B$. The position factors of Y.3 are one apart from the rotation partition and the fixed local windows. The group log norms are at most $4\log r+O(1)$, hence the group cutoffs are one for $L\ge r$ at large $r$. Choose $c_0$ as in P after fixing the windows. The critical evaluation on $D\le c_0\ell$ lies in their inner plateaus, including that of $e$. Apply (4) with the smooth amplitude of M. The derivative budget in P.2 uses only fixed orders. With $\chi=\min(1,u^{-8})$, the common factor is $mu^4$. The four relative costs from P.2--P.3 are
\[
 \chi m^{-1}(1+u),\qquad \chi u/m,\qquad
 \chi\ell^{-2},\qquad \chi u^2/m ,
\]
where the third omits the common logarithmic weight and the others retain it. The powers $u^4,u^5,u^6$ sum after multiplication by $\chi$. The third gains $b^8$ below one and costs $O(r^{-1})$ after integration. The other three cost $O_J(B^{1-J})$. The excluded shells cost $O_J(B^{-J-3})$ by P.3. The linear model on these shells is estimated separately.

The height exchange in W.3 and the affine plane change in I give the three transforms. R and R.2 give the negative sign and coefficient, with the rotation weights summed by I.1. Extending the model in $b$ costs $O(r^{-4}B^8)$ plus arbitrary inverse powers by I. This proves the complete signed estimate for $e$, uniformly for $L\ge r$.

\clearpage\marksection{Y.5}{Y.5 Closing the finite-mode comparison}\sect{Y.5 \quad Closing the finite-mode comparison}
\sub{A direct alternative to the fourth primitive}
At the same $L\ge r$, take finite $Q\ge r^{13/10}$. The exterior difference costs two copies of Y.2. On the interior set $b_0=C r/Q$, with $C>\max(1,\sup|s h'|/3)$. Below $b_0<1$, Y.3's absolute high-mode estimate and low-mode estimate apply to any interval of omitted modes. Taking seven horizontal operations gives
\[
 \ell^{-4}m^5\sum_D D^4(1+D/b^2)^{-7}
 \lesssim r b^5 .
\]
Its integral is $O(r b_0^5)=O(r^{-1/2})$.

For $b_0\le b\le r$, the angular derivative of the phase divided by $|k|$ has absolute value at least three for every $|k|>Q$. Indeed $m/|k|\le1/C$ and the Fourier phase contributes $\pm6$. Two angular operations after stationary integration cost $O(|k|^{-2})$. No angular differentiation of the series is used. The sum with $|d_k|$ costs $O(Q^{-5/2})$. With seven horizontal operations the remaining density is bounded by
\[
 C Q^{-5/2}r^{5/2}
 \begin{cases}b^{7/2},& b<1,\\ b^{-5/2},&1\le b\le r .\end{cases}
\]
Both powers are integrable with $db/b$, so the cost is $O(r^{-3/4})$. For $b>r$ the direct small-$m$ bound suffices. Thus the finite and complete annuli for $e$ agree up to arbitrary inverse logarithmic order. The case $Q=\infty$ requires no comparison.

\sub{Conclusion}
By linearity and Y.3 the general real case follows from
\[
 A_{Q,S,L}(\varphi;a)-a_*P_\varphi(S)
 = A_{Q,S,L}(\varphi;a^\circ)
 +a_*[A_{Q,S,L}(\varphi;e)-P_\varphi(S)] .
\]
Choosing $J>K+2$ proves estimate 3. Bounded ranges of $S\ge1$ follow from A.1 and the kernel moment bound. All choices depend only on fixed data and finitely many test seminorms at the requested order. The proof uses the local estimates of the main paper, independently of the global conclusions in Sections 4, 6.2 and 7.
\clearpage\marksection{Z}{Z Checks on the changes of variables}\sect{Z \quad Checks on the changes of variables}
\sub{A direction-sensitive test of the pairing}
In the notation of I.1 let the chart rotation act by $W'=U_gW$. Then
$\Re\tr((W')^\dagger Z')=\Re\tr(W^\dagger U_g^\dagger Z')$.
The matrix $U_g$ preserves the form with weights $1,2,1$, since the Hilbert--Schmidt norm of the traceless matrix in Section 1 uses those weights. The coefficient pairing of Section 1 uses weights $1,1,1$. For instance with $g$ having rows $(1,1),(-1,1)$ divided by $\sqrt2$, the middle column of $U_g$ is $(1,0,-1)^t$. Its length is $\sqrt2$. Thus replacing $U_g^\dagger$ by $U_g^{-1}$ would in general change the argument of the dual window. Evenness of a window does not remove this issue.

\sub{Exact determinant angle}
On a resonant patch, take the determinant of the expression in D before expanding around the critical point. The factors $\det U$ cancel, $\det\exp Y=1$ and the inverse basis has determinant one. For $D_*=\pm3\sqrt3$ this gives
\[
 \det Z^\dagger=-i\sigma(ms)^3e^{3i\theta}/D_*,
 \qquad
 |\Re(\gamma\det Z)|
 =|\gamma|(ms)^3|\sin(3\theta-\arg\gamma)|/|D_*|.
\]
It follows that the angular factor is independent of all stationary and horizontal variables even off the stationary point. For the partial series the same conclusion holds since shifting by $\pi$ and reflecting the cosine argument preserve each symmetric truncation. A real multiplier alone would not detect a reversed sign on $\arg\gamma$.

\sub{Logarithmic measures}
The numerical check uses the variable $\log|A_1|$ at fixed $P$, and $\log s$ at fixed position. The resulting absolute real determinants at the base are $\ell^{-2}H_P^{-6}$ and $9(ms)^{18}/27^3$, respectively. The first uses $d\log |A_1|=db/b$ at fixed $P,r$, and the second uses $d\log s=ds/s$. Thus the dual density in $ds$ has power 17. The full derivative is block triangular since the physical position is independent of the dual variables. These checks fix the measure convention in R.

\clearpage\marksection{Z.1}{Z.1 Uniformity and numerical checks}\sect{Z.1 \quad Uniformity and numerical checks}
\sub{Two orders of limits}
In Y.2 fix the annulus and first work on finite sums of position and frequency shells. After the adjoints the first exterior terms containing a derivative of the excision have a common strip factor. With the cofactor notation of C it satisfies
\[
 A_0\int_{|\Re P|\le2\epsilon}|\Re P|^{-1/2}\,dw
 \lesssim \frac{A_0}{\sqrt{H_0}}\sqrt{\epsilon/H_0}
 \lesssim\sqrt\epsilon
\]
on the fixed box, since $H_0\ge E/C\ge1$. The symbol times a window derivative instead has the integrable bound of C.1 and converges on each shell. The geometric frequency bounds and the position sum of A.1 allow removal of the finite shell restrictions by domination. The excision is never differentiated in the initial transverse operation of C. In particular this argument needs no estimate on two transverse derivatives of the cusp.

In Y.5 the split at $Cr/Q$ is made at each annular radius with the same final cutoff $Q$. For final radius $R$ and every $S\le R$ the inequality $Q\ge R^{13/20}$ implies $Q\ge S^{13/20}$. Similarly $L\ge\sqrt R$ implies $L\ge r$. Thus increasing $Q$ can only decrease the bound $r(Cr/Q)^5$ and the bound $(r/Q)^{5/2}$, even if the lower interval becomes empty. No interchange of the limits of $\arg\gamma$ and $Q$ is used.

\sub{Scope of the controls}
The numerical test uses $P=0.6-0.8i$, $\alpha=0.371$, $m=2.75$, $s=1.3$, both ordered families and scales $100,10^6$. It evaluates real Jacobians by central differences with fixed determinant-one changes of basis for conditioning. A separate one-dimensional check integrates
\[
 \lambda^{3/2}\int_{-d}^d
 \cos(3\lambda\sin\theta)|\sin3\theta|^{1/2}
 \exp\{1-(1-(\theta/d)^2)^{-1}\}\,d\theta,\qquad d=0.35 .
\]
At $\lambda=1024$ this gives about $-0.41777276$ against the limit $-\sqrt{\pi/2}/3$ from the cusp calculation. These local tests help distinguish signs and measure factors. They provide no certified quadrature error, no estimate of the onset of the full asymptotic regime and no external validation of the proofs.

\clearpage
\fancyhead[L]{\small\color{ink}\textsf{Q-SPACE FOUNDATIONS \quad / \quad SUPPLEMENT}}
\marksection{supp}{Supplementary results}

{\color{accent}\sffamily\small SUPPLEMENTARY RESULTS \quad / \quad SUPPORTING ANALYSIS}\par
{\color{ink}\LARGE\bfseries Window dependence, sampling and alternative proofs\par}
\sub{Scope and notation}
This supplement uses the definitions and equation numbers of the main paper on the determinant integral over three copies of $SL(2,\C)$. Appendix Y of the main paper gives the internal proof of the estimates in Section 2.1. The main paper proves a wider detection result in Theorem III. Section 7.3 below retains the simpler sufficient range for use in T.4.

\sub{Consequences and extensions}
\nav{K}{K \quad Fixed cutoffs and the ambiguity of the finite part}
\nav{R.3}{R.3 \quad Radial windows and transform checks}
\nav{7.3}{7.3 and T \quad Sampling, signed growth and cluster values}
\nav{X}{X \quad Finite-mode estimates and wider group cutoffs}
\sub{Alternative proofs and checks}
\nav{S}{S \quad Necessity from a single annulus}
\nav{U}{U and U.2 \quad Quantitative localization}
\nav{Q}{Q \quad First correction to the stationary expansion}
\nav{V}{V \quad Differentiation of the normalized remainder}
\nav{W}{W \quad Direct plane transform and improved tail}
\nav{L}{L and M.3 \quad Alternative cutoff estimates}
\nav{J.2}{J.2 \quad Pairing and scale factors}
\sub{Cross-volume references}
Sections 1--8 except 7.3, equations (1)--(5), Appendices A--I, J through J.1, M through M.2, N--P, R through R.2, U.3 W.3, Y and Z are in the main paper. In particular W.3 supplies the height-limit argument for either plane transform. The numerical examples are checks of individual identities and estimates.
\clearpage\marksection{K}{K What fixed cutoffs can explain}\sect{K \quad What fixed cutoffs can explain}
\sub{A comparison at fixed group radius}
Fix finite $L$ and let $B_L^\gamma(a)$ be the integral of Section 1 with the complete symbol and no dual window. For each $N>0$,
\[
 |\T(a)-B_L^\gamma(a)|\le C_{L,N,a,\gamma,\zeta}
 (Q^{-1/2}+R^{-N})\qquad(Q,R\ge1).
\]
Indeed the trace restriction in A keeps $s_0$ away from zero. Since $g_j=\cosh z_j\,I+s_0(q_j)X_j$, the group cutoffs bound all entries of $W$. The pullback is smooth: the radial packets are even at zero, and on compact sets of centers their derivatives at large distance are bounded by a constant times exponential decay of rate one per leg. This follows by differentiating the sine integral and using the hyperbolic distance formula away from zero. Four such factors dominate the volume growth of rate two. Thus $H_L$ is smooth and compactly supported. Its Fourier transform is Schwartz. The coefficient tail in Appendix A gives a pointwise error $O_\gamma(Q^{-1/2}|Z|^{3/2})$, and the omitted window lies beyond a fixed positive multiple of $R$. Integration proves the bound.

\sub{Two connections with zeta integrals}
For fixed $L$ the complete integrand pairs a Schwartz function with $|p_\gamma|^{1/2}$ for the real polynomial $p_\gamma(Z)=\Re(\gamma\det Z)$. The family $|p_\gamma|^z$ in this pairing is already holomorphic for $\Re z>0$ by dominated differentiation, since $x^\delta|\log x|^j$ stays bounded near zero for $\delta>0$. In particular the exponent used here is regular at fixed $L$.

Alternatively each mode on invertible matrices has, up to a scalar, the factor
\[
 |\det Z|^{1/2}(\det Z/|\det Z|)^{2k}.
\]
These are determinant powers with angular characters, as in local zeta theory. Li [3, Theorems 3.12--3.13] treats continuation and functional equations under representation and test function hypotheses. Even a mode formula leaves the dependence on the growing family of test functions and the summation over $k$ to control. In the complete symbol $p_\gamma$ can vanish on invertible matrices: take $Z=\operatorname{diag}(i/\gamma,1,1)$. A description only on the singular determinant locus misses this angular zero. Its coincidence with a critical phase zero in Section 4 is the relevant distinction between real and nonreal parameters.

\clearpage\marksection{K.1}{K.1 The trace functional and related work}\sect{K.1 \quad The trace functional and related work}
\sub{Continuity from Theorem II}
Give $\mathcal A$ its fixed-support smooth topology. Under Theorem II the finite part is continuous. Indeed, choose $R=n$, $Q=L=n$ for positive integers $n$. At each $n$ the subtracted functional is continuous by compact integration and continuity of evaluation. Its values converge on every weight. The uniform boundedness principle on the Fr\'echet space $\mathcal A$ gives equicontinuity and hence continuity of the limit. In particular restriction to test functions inside the open trace polydisc defines a distribution. This argument supplies no numerical bound on its order.

Let $e\in\mathcal A$ satisfy $e_*=1$. Any two linear prescriptions agreeing on the entire convergence space for real $\gamma$ differ by $c\,a_*$, since $a-a_*e$ lies in that space. Agreement only on tests supported away from $\tau_*$ would be weaker: even a first derivative of point evaluation vanishes there. Brunetti and Fredenhagen [1, Theorems 5.2--5.3] control extensions by scaling degree. We have not computed that degree in the six real trace variables. The growth exponent in dual radius is a different quantity.

\sub{Scope of the comparison}
Felder and Kazhdan [2, Theorem 1.1] relate changes of regularization to residues for singular forms. Here the comparison concerns a family of dual windows, with its equivalence criterion given by the two directional averages in Section 8. The specific claims to test for priority are that criterion, the independent three-cutoff classification and the explicit subtraction in its stated rate range. The one-dimensional ambiguity follows formally once the convergence space is identified. The comparison does not establish priority.

\sub{References for Appendices K and K.1}
{\small
[1] R. Brunetti and K. Fredenhagen, \emph{Microlocal analysis and interacting quantum field theories: Renormalization on physical backgrounds}, arXiv:math-ph/9903028.

[2] G. Felder and D. Kazhdan, \emph{Regularization of divergent integrals}, arXiv:1611.05057.

[3] W.-W. Li, \emph{Generalized zeta integrals on certain real prehomogeneous vector spaces}, arXiv:1912.00809.
}
\clearpage\marksection{R.3}{R.3 A radial consequence and independent checks}\sect{R.3 \quad A radial consequence and independent checks}
\sub{Corollary for radial windows}
If $\zeta(Z)=f(\|Z\|_F^2)$, put $d(x)=(1+2x(1-x))/3$. By I.1,
\[
 M_\zeta(s)=4\pi^2\int_0^1 f(s^2d(x))\,dx .
\]
In particular the total mass near zero is $4\pi^2$, and the mean squared direction norm is $4/9$. The direction average determines an admissible radial window uniquely. Indeed for the difference $g=f_1-f_2$ the support is compact in $(0,\infty)$. If the averages coincide, multiply their difference at $s=\sqrt y$ by $y^{z-1}$ and integrate in $y$. Since $1/3\le d(x)\le1/2$, absolute integration gives
\[
 0=\left(\int_0^1 d(x)^{-z}\,dx\right)
    \left(\int_0^\infty g(t)t^{z-1}\,dt\right).
\]
For real $z$ the first factor is positive. Taking positive integers gives all polynomial moments of $g$ equal to zero. Uniform polynomial approximation of $\bar g$ on a compact interval containing its support gives $\int|g|^2=0$. Hence $g=0$ by continuity. Under Section 8, for real $\gamma$ and $a_*\ne0$, distinct radial windows therefore have unbounded integral difference in the stated rate regime. This conclusion concerns boundedness, not a pointwise divergence law.

\sub{Checks of the plane factor}
For an auxiliary Gaussian weight $w(p)=p^2e^{-p^2/4}$, outside the compact-support hypotheses, the sine integral gives $f_w(d)=2\sqrt\pi\,d e^{-d^2}/\sinh d$. The direct radial transform at frequency $k$ is
\[
 4\pi^{3/2}yt\int_{|\log(t/y)|}^\infty
 d e^{-d^2}J_0(k\sqrt{2yt\cosh d-y^2-t^2})\,dd .
\]
A numerical check compares this with $ytC(ky,kt)$ using finite numerical integration ranges. At $(y,t,k)=(1,1,1),(2,1,1/2),(1,3/2,2)$ the respective values agree to twelve decimal places, approximately $8.351438770934$, $11.774473427390$ and $2.901626593260$. These are numerical controls without certified quadrature errors. A separate calculation reconstructs both five-variable Hessians by polarization and checks the full dual Jacobian in the nine complex directions of R.
\clearpage\marksection{7.3}{7.3 What sampling can certify}\sect{7.3 \quad What sampling can certify}
\sub{Geometric sampling beyond the first overlap}
Put $p_-=\min\supp v_4$ and $p_+=\max\supp v_4$. Then $0<p_-<p_+$. Under the hypotheses of (2), the same exponent holds on $R_n=R_0e^{nh}$ for every $R_0>0$ and
\[
                 0<h<\frac{2\pi}{p_++p_-}. \tag{7a}
\]
This includes $h=\pi/p_+$ and some larger spacings. We need a nonzero part of the sampled spectrum and an open gap. Full recovery of the spectrum is unnecessary.

\sub{A gap and an interval with a single contribution}
For $a_*\ne0$ put $f=-C_\gamma K_\zeta*G$, so $P_\zeta(R)=\sqrt R f(\log R)$. By Sections 6.2 and 7.2, $f$ is nonzero and Schwartz. The exponential moments in Section 6.2 make $\widehat K_\zeta$ analytic in $|\Im\xi|<1/2$. It cannot vanish on an interval. Hence $\widehat f$ is supported in $p_-\le|\xi|\le p_+$ and is nonzero somewhere in every interval $(p_-,p_-+\eta)$, $\eta>0$, by the definition of support of $v_4$ and Section 7.1. This holds for complex windows as well.

Write $t_0=\log R_0$, $q=2\pi/h$. The smooth periodic function
\[
 D(\theta)=\frac1h\sum_{j\in\mathbb Z}
 e^{it_0(\theta+2\pi j)/h}\widehat f((\theta+2\pi j)/h)
\]
has coefficients $a_n=f(t_0+nh)$ in the convention $D=\sum_n a_ne^{-in\theta}$ by substitution in Fourier inversion. The sum is locally finite. Since $q>p_++p_-$, the function vanishes near zero. For
$p_-<\theta/h<\min(q-p_+,q/2,p_+)$ only $j=0$ can contribute. This interval is nonempty and the preceding support argument proves $D\ne0$ for every offset.

\sub{Consequence}
Exponential decay of $a_n$ for positive $n$ would extend $\sum_{n\in\mathbb Z}a_n z^n$ to an outer annulus, continuously to its inner circle by rapid decay. On $z=e^{-i\theta}$ its boundary value vanishes near $\theta=0$. Extension by zero and the identity theorem contradict $D\ne0$. Any exponent strictly below $1/2$ in (2) on this grid would force such decay by (1). The upper bound and the case $a_*=0$ follow from the main paper. No optimality at the boundary of (7a) is claimed.
\clearpage\marksection{T}{T Two-sided growth and finite cluster values}\sect{T \quad Two-sided growth and finite cluster values}
\sub{Theorem T.1}
Fix real $\gamma\ne0$, $a_*\ne0$ and an admissible dual window with real-valued $M_\zeta$ (in particular any real window). Write $B=\FP^\gamma(a)$ and choose any $Q(R),L(R)$ satisfying (1) eventually. Assume Theorem II. Put
\[
 Y(R)=\frac{\T(a)-B}{a_*},\qquad x_+=\max(x,0).
\]
Then for both $\sigma=\pm1$ and every $\varepsilon>0$,
\[
 \limsup_{R\to\infty}
 R^{-1/2+\varepsilon}(\sigma\Re Y(R))_+=+\infty,\qquad
 \Im Y(R)\longrightarrow0.
\]
The set of all finite subsequential limits of the original integral is exactly
\[
                         B+a_*\R .
\]
Both conclusions persist on any increasing unbounded grid with
$R_{n+1}-R_n=O(\sqrt{R_n}(1+\log R_n)^A)$ for fixed $A\ge0$, including integer radii. The cutoffs may vary discontinuously. The main-term claims below use only the explicit formula and Section 7.1.

\sub{Lemma T.2 (a gap at frequency zero)}
Let $f$ be a nonzero real Schwartz function with smooth compactly supported Fourier transform vanishing on $(-b,b)$ for some $b>0$. Neither $f_+$ nor $(-f)_+$ is $O(e^{-dt})$ as $t\to+\infty$ for any $d>0$.

For $\Re z>0$, inversion and absolute integration give
\[
 H(z)=\int_0^\infty e^{-zt}f(t)\,dt
     =\frac1{2\pi}\int_{\supp\widehat f}
                  \frac{\widehat f(\xi)}{z-i\xi}\,d\xi .
\]
The right side extends holomorphically to $|z|<b$. Suppose $f_+=O(e^{-dt})$ as $t\to+\infty$. Its half-line Laplace transform is holomorphic for $\Re z>-d$. Subtracting $H$ extends the transform of $g=(-f)_+$ to $|z|<\min(b,d)$. For $0<r<\min(b,d)$ Cauchy's estimate and differentiation from the positive real axis give
\[
 \int_0^\infty t^n g(t)\,dt\le C_r n! r^{-n}\quad(n\ge0).
\]
All moments are finite since $g\le |f|$. By positivity, summing the exponential series gives $\int_0^\infty e^{ct}|f(t)|\,dt<\infty$ for $0<c<r$. Thus $\widehat f$ is holomorphic in $0<\Im z<c$ with continuous boundary values at the real axis. Extension by zero across the gap as in Section 7.2 gives a contradiction. Replacing $f$ by $-f$ proves the other assertion.

\clearpage\marksection{T.3}{T.3 Proof and sampling}\sect{T.3 \quad Proof and sampling}
\sub{From the gap to the two signs}
Set $f=-C_\gamma K_\zeta*G$. The moment bound in Section 6.2 makes $\widehat K_\zeta$ smooth. The formula for $\widehat G$ gives compact smooth Fourier support separated from zero. Hence $f$ is Schwartz and is real by the assumption on the direction average and reality of $K_{ip}$ on the positive axis. If $f=0$, the scaling identity forces $P_{\zeta_2-\zeta}=0$, contradicting Section 7.1 since $M_\zeta$ is constant nonzero near zero and vanishes at infinity.

For $0<\varepsilon<1/2$ apply Lemma T.2 with $d=\varepsilon$. Since $P_\zeta(R)=\sqrt R f(\log R)$, each signed positive part divided by $R^{1/2-\varepsilon}$ has infinite limsup. This implies the assertion for larger $\varepsilon$ as well. By (1), $Y(R)=P_\zeta(R)+o(1)$ uniformly in the allowed cutoffs. This proves the signed claims and confines all finite cluster values of the integral to the stated line.

\sub{Every point on the line occurs}
For any $u\in\R$ there are arbitrarily late radii at which $P_\zeta$ is above $u$, followed by radii where it is below $u$. Continuity supplies $S_j\to\infty$ with $P_\zeta(S_j)=u$. Equation (1) then gives the limit $B+a_*u$. In particular $u=0$ realizes the prescribed finite part along a subsequence of uncorrected integrals.

For the grid assertion, differentiate only the explicit term:
\[
 P_\zeta'(R)=R^{-1/2}\bigl(\tfrac12 f(\log R)+f'(\log R)\bigr).
\]
On $[R_n,R_{n+1}]$ the resulting variation is $O_N((1+\log R_n)^{A-N})$ for every $N$. Taking $N>A$ allows rounding down both the level crossings and the large signed excursions with $o(1)$ error. Since $R_{n+1}/R_n\to1$, the powers in the signed statement are preserved. This argument requires no interpolation of the original cutoffs.

\sub{Limits of the assertion}
A fixed geometric grid in Section 7.3 has much larger gaps. Its absolute growth exponent alone gives no level-crossing argument. For complex $M_\zeta$, the real projection still obeys the signed growth conclusion by applying the proof to $\Re\zeta$, whose average near zero is unchanged. The line conclusion requires control of the other projection and is asserted here only for real $M_\zeta$.
\clearpage\marksection{T.4}{T.4 Geometric sampling and common subsequences}\sect{T.4 \quad Geometric sampling and common subsequences}
\sub{Signed excursions survive the sampling of Section 7.3}
Under the assumptions of T.1 take $R_n=R_0e^{nh}$ with
spacing satisfying (7a). Both signed limsup statements of T.1 hold on this grid. By Theorem III they also hold for $2\pi/h>p_+$ whenever the periodic sum is nonzero. We make no claim here about its finite cluster set.

Use the real $f$ of T.3 and the periodic sum $D$ of Section 7.3 with coefficients $a_n=f(t_0+nh)$. That argument gives a gap around zero and $D\ne0$ even in the overlap range. For $|z|<1$,
\[
 A(z)=\sum_{n\ge0}a_n z^n
     =\frac1{2\pi}\int_{\supp D\cap[-\pi,\pi]}
             \frac{D(\theta)}{1-ze^{i\theta}}\,d\theta .
\]
The gap around zero gives continuation to a disk around $z=1$. If $(a_n)_+=O(e^{-dn})$ for some $d>0$, the generating function of $b_n=(-a_n)_+$ likewise extends there by subtraction. Since $b_n$ decays faster than every power, taking each derivative at $z=1$ from the left and applying Cauchy's estimate in a sufficiently small disk gives, for some $r>0$,
\[
 \sum_{n\ge k}\binom nk b_n\le C r^{-k}\qquad(k\ge0).
\]
Summing against $s^k$ for $0<s<r$ gives $\sum b_n(1+s)^n<\infty$. Thus $a_n$ decays exponentially for positive $n$. The Laurent series $\sum_{n\in\mathbb Z}a_n z^n$ now extends to an outer annulus and vanishes on a boundary arc since its value at $e^{-i\theta}$ is $D(\theta)$. The uniqueness argument of Section 7.3 contradicts $D\ne0$. Applying the same reasoning to $-f$ proves the other sign. Use $d=h\varepsilon$ and (1) to conclude for $0<\varepsilon<1/2$.

\sub{One sequence for all trace weights}
For continuous radii or the finer grids of T.1, fix $u\in\R$. The radii chosen in T.3 depend on the explicit term and $u$ alone. Along this same sequence, for every $a\in\mathcal A$ the uncorrected integrals converge to $\FP^\gamma(a)+u\,a_*$. Conversely, convergence on a single test with $a_*=1$ forces convergence of the explicit term, hence pointwise convergence on all tests by (1). This classifies the pointwise subsequential limits of the functionals. No uniformity in a varying test is required.
\clearpage\marksection{X}{X Finite modes and a wider group cutoff}\sect{X \quad Finite modes and a wider group cutoff}
\sub{Proposition X.1}
Assume the fixed-radius estimate (3), N.1, the local chart and stationary estimates of D--G and M, and the complete annular expansion of Section 5 at $L=\infty$. Fix $\delta>0$ and $A\ge0$. For all sufficiently large $R$, the conclusion of Theorem II holds with the same subtraction and finite part under
\[
 Q\ge R^{1/2+\delta},\qquad
 L\ge 2\log R-2A\log(1+\log R). \tag{X1}
\]
Constants may depend on $A,\delta$. The missing-mode comparison on resonant patches needs only
\[
 N=\max\{6,\lceil 9/2+1/(4\delta)\rceil\}
\]
horizontal integrations on shells with $u_D>1$. This count excludes the proof of the complete expansion and the exterior estimates. For the original exponent $13/20$ it is seven. The group comparison below uses the same local bounds.

\sub{A uniform interval estimate}
Put $r=\sqrt S$, $m=r/b$, $\ell=rb$ and take $m\ge1$. After the horizontal operations and stationary integration, suppress the factor $m^{-13}$ and the exponential $e^{imsh(\theta)}$. The remaining amplitude has its first three angular and first two radial derivatives bounded by the integrated majorant $M_N$ of Section 3, up to fixed constants. Here and below one applies the estimates at fixed common point and then integrates the majorant as in M.2. Smooth powers of $s$ are harmless on its compact positive interval. None of these operations differentiates the angular symbol.

For any interval of modes, finite or infinite, the sum after angular and radial integration costs at most $C m^{-3/2}M_N$. Indeed choose $c>0$ so $6c<\inf|s h'|/2$. For $|k|\le cm$, three angular integrations cost $O(m^{-3})$ against the absolutely summable coefficients. For the rest, integrate twice in $s$ or use the absolute bound, giving $(1+m|h|)^{-2}$. Its angular integral is $O(m^{-1})$ by monotonicity and the derivative gap. The coefficient sum there is $O(m^{-1/2})$. The argument also applies to the union of the positive and negative tails. Absolute summability permits passage from finite intervals to infinite ones.

\clearpage\marksection{X.2}{X.2 A split depending on the actual cutoff}\sect{X.2 \quad A split depending on the actual cutoff}
Fix $C>1$ larger than $\sup |s h'|/3$ on all patches. Put $b_0=Cr/Q$ for finite $Q\ge S^{1/2+\delta}$. Then $b_0\le C r^{-2\delta}<1$ for sufficiently large $S$. For $Q=\infty$ the difference vanishes.

\sub{Below $b_0$}
Apply the interval estimate to the omitted modes. The cost per $db/b$ is bounded by
\[
 \W_J(\ell)\ell^{-4}m^5
 \sum_{D\ge1\ {\rm dyadic}}D^4(1+D/b^2)^{-N}
 \lesssim_N \W_J(rb)\,r b^{2N-9}.
\]
Write $p=2N-9\ge3$. Up to $r^{-1/2}$ the integral is $O(r^{1-p/2})$. Above that split it is at most $C_{N,J}\W_J(r)\,r^{1-2\delta p}$, since $\ell\ge\sqrt r$. The last power is nonpositive. At equality the logarithmic weight is retained. If the split lies above $b_0$, only the first estimate is needed.

\sub{Above $b_0$ up to $r$}
For $|k|>Q$, $m/|k|\le1/C$. The angular phase divided by $|k|$ is $6\operatorname{sgn}(k)\theta+(m/|k|)s h(\theta)$ up to a constant. Its derivative has modulus at least three and its next two derivatives are bounded. Two integrations on the compact angular patch therefore cost $O(|k|^{-2})$. Including $d_k$ and summing gives $O(Q^{-5/2})$. There is no radial gain needed here. The resulting bound per $db/b$ is
\[
 C_{N,J} Q^{-5/2} r^{5/2}\W_J(rb)
 \begin{cases}
 b^{2N-21/2},&b<1,\\
 b^{-5/2},&b\ge1 .
 \end{cases}
\]
Indeed the factor before the shell sum is $\ell^{-4}m^{13/2}$ and the shell sum costs $O_N(b^{2N})$ or $O_N(b^8)$ respectively. Both powers are integrable at their respective ends for $N\ge6$. The integral is $O_\delta(r^{-5\delta})$. For $b>r$ use the direct volume estimate in Section 3 for each symbol. The two exterior errors are bounded separately by N.1. This proves the required annular comparison to arbitrary logarithmic order at infinite group radius.

\clearpage\marksection{X.3}{X.3 Group windows and summation}\sect{X.3 \quad Group windows and summation}
Let $B_R=1+\log R$ and keep the final $Q,L$ fixed throughout $1\le S\le R$. Compare the finite and infinite group factors at the same angular cutoff. The exterior difference is $O_J((1+L)^{-J})$ by N.1. On the resonant support of the difference or its derivatives, the normalized group norms of M.2 give
\[
 \ell\gtrsim e^{L/2}\ge R B_R^{-A},\qquad
 b\gtrsim R B_R^{-A}/r,\qquad
 m\lesssim (S/R)B_R^A .
\]
Thus $b>1$ uniformly for large $R$, and $\W_J(\ell)\lesssim_{A,J} B_R^{-J}$. All local derivative estimates apply to the difference by linearity, with the same support restriction. At $m\ge1$ the interval estimate of X.1 for the retained modes and the $O_N(b^8)$ shell sum give
\[
 C_J\W_J(\ell)\ell^{-4}m^5 b^8=C_J\W_J(\ell)m .
\]
For $m<1$ the direct bound uses $m^{39/2}\le m$. Integration in $db/b$ therefore costs at most $C_{A,J}B_R^{A-J}S/R$. The geometric sum of $S/R$ up to the last partial annulus is bounded. At radius one use A.1. The exterior sum loses at most one logarithm since $L\gtrsim\log R$. Choosing $J>K+A+2$ gives an overall $O_K(B_R^{-K})$ group error.

For the angular comparison at infinite group radius, start at $T=R^{1/100}$. Equation (3) gives $O(R^{-11/200-\delta/2})$ there. On each subsequent annulus $Q\ge S^{1/2+\delta}$. Sum X.2 using the uniform windows of S.3 and order $J>K+2$. This bounds the total angular difference by $O_K(B_R^{-K})$. Finally Section 6.2 at complete cutoffs uses only the complete expansion and the scaling identity. Adding the two differences proves X.1 without using Section 6.1 or the finite-cutoff assertion of Theorem II.

\sub{Range}
For example $L=2\log R-2\log(1+\log R)$ is allowed for sufficiently large $R$. The estimate does not cover $L=(2-c)\log R$ for fixed $c>0$ or $Q$ comparable to $\sqrt R$. No necessity of these rates is claimed.

\clearpage\marksection{X.4}{X.4 Audit of Theorem I and the dependence on inputs}\sect{X.4 \quad Audit of Theorem I and the dependence on inputs}
\sub{Uniformity in the convergent directions}
If $a_*=0$, the horizontal fields leave the trace weight unchanged at fixed stationary variables. At the critical point this weight is $O(D/\ell)$ since the displacement of the critical point is $O(D/\ell)$. The stationary remainder costs $m^{-1}$ by G. Thus the interval argument of X.1 gains $m^{-1}(1+u_D)$, with no assumption on $Q$ relative to $m$.

For $a_*\ne0$ and fixed nonreal $\gamma$, take $\beta=\arg\gamma$ and restrict to the inner interval of G. Here $|\sin(3\theta-\beta)|\ge c_\gamma>0$. For integers $1\le j\le l$ the geometric sum and monotonicity in A give
\[
 \left|\sum_{k=j}^l d_k e^{2ik(3\theta-\beta)}\right|
 \le |d_j|/|\sin(3\theta-\beta)|.
\]
Indeed every unweighted partial sum starting at $j$ is bounded by the reciprocal sine and the Abel weights telescope to $|d_j|$. The same holds for negative modes. Apply this after radial integration, whose amplitude is common to all modes. The high part gains $m^{-3/2}$ from the sum and $m^{-1}$ from angular integration. The low part costs $m^{-3}$. The outer angles separately require the complementary estimates of G. The constants here need not stay bounded near the real axis.

Both inner cases therefore give the bound of Section 4 with $N=9$ since $\ell^{-4}m^{39/2-13-5/2}=b^{-8}$. Adding N.1 and the small-$m$ estimate, Section 4 proves sufficiency by (3) and summation. Necessity uses the complete expansion, (3) and Section 7 via S.1. It uses no finite-mode decay estimate from X.2.

\sub{Conclusions of this audit}
The complete expansion remains the shared analytic input to necessity and the finite part. X.2--X.3 isolate a route around the fourth-derivative estimate of Section 6.1. The wider rates also transfer to the growth and cluster conclusions whenever their other hypotheses hold. The present checks do not independently establish the exterior and stationary inputs. A separate calculation checks the exponents with rational arithmetic and tests the Abel bound on 216 finite intervals and phases. Those tests are supplementary to the argument above.
\clearpage\marksection{S}{S A direct necessity proof for Theorem I}\sect{S \quad A direct necessity proof for Theorem I}
\sub{Proposition S.1 (one annulus suffices)}
Fix an admissible window $\zeta$, a real $\gamma\ne0$ and a weight with $a_*\ne0$. Let $T_R$ denote the integral at dual radius $R$ with $Q=\lceil R^{40}\rceil$ and $L=R$. Under (3) and the complete annular estimate of Section 5 for the single test $\varphi(Z)=\zeta(Z/2)-\zeta(Z)$, one has
\[
 \limsup_{S\to\infty}
 \frac{\log(1+|T_{2S}-T_S|)}{\log S}=\frac12.
\]
The large angular exponent is chosen for the elementary comparison (3). It is not an asserted threshold. This conclusion suffices for the necessity in Theorem I without constructing a finite part.

\sub{Proof}
Let $U_R$ denote the complete integral at fixed $R$. It is defined by A.1 and the compact dual window. Applying (3) with $J=20$ at each of $R=S,2S$ gives
\[
 |T_R-U_R|\lesssim R^{39/2}(R^{-20}+R^{-20})=O(R^{-1/2}).
\]
The two complete integrals have the same position factor and symbol. Their difference is exactly $A_{\infty,S,\infty}(\varphi;a)$. Thus Section 5 gives
\[
 T_{2S}-T_S=-a_* C_\gamma\sqrt S\,F(\log S)
       +O_K(\mathcal W_K(S)),\qquad F=K_\varphi*G .
\]
Here only the complete annular calculation is used. There is no summation in $S$ and no application of (5) at finite $Q$.

The average $M_\varphi(s)=M_\zeta(s/2)-M_\zeta(s)$ cannot vanish identically. Otherwise iteration gives $M_\zeta(s)=4\pi^2$ everywhere, contradicting compact support. The annular Mellin calculation in Section 7.1 therefore gives $F\ne0$. By Section 7.2 this bounded function cannot be $O(e^{-dt})$ at positive infinity for any $d>0$. A limsup strictly below $1/2$ would imply such a bound by the displayed difference formula, taking $0<d<1/2$ sufficiently small. Boundedness gives the reverse inequality. This proves the claim.

\clearpage\marksection{S.2}{S.2 Order of proof and scope}\sect{S.2 \quad Order of proof and scope}
A common finite limit would make $T_{2S}-T_S$ tend to zero. In fact $T_R$ is unbounded on the chosen path, since a bounded function has bounded differences. This says nothing about divergence on every path. It also does not by itself give the upper bound of (2) for individual integrals.

\sub{Which results use which estimates}
\begin{enumerate}
\item \textbf{Sufficiency in I.} Use A.1 for (3), N for the exterior, and the smooth bounds in M with the stationary and angular estimates of G and Section 3. The annular bound must be uniform in finite $Q,L$ for each fixed $\gamma$. The nonreal estimate may deteriorate as $\Im\gamma$ approaches zero. For $D=\min(Q,R,L)$ and $T=D^{1/40}$ the two low-radius powers in (3) are $D^{-1/80}$ and $D^{-41/80}$. Summing the high annuli loses one logarithmic power. Neither (4) nor the coefficient $C_\gamma$ is used here.
\item \textbf{Necessity in I.} Proposition S.1 uses (3), the complete annular expansion, and annular detection. For the expansion the exterior argument uses the corrected gap in O. On the resonant patch E and G give the phase geometry for Q, M supplies smooth bounds, and P applies (4). The tails in H and the transform in I lead to the coefficient checked in R. Only nonvanishing of the coefficient is needed in S.1. The radial corollary in R.3 is not an input.
\item \textbf{Finite part in II.} The same complete expansion is required for a family of annular differences. Section 6.1 controls the missing modes. For every intermediate $S\le R$, the final restrictions on $Q,L$ imply the two bounds in (5). Thus both signed expansions can be subtracted with $Q,L$ fixed during summation. Section 6.2 uses no obstruction result. At $R^{1/64}$ the powers from (3) are $39/128-13/40=-13/640$ and $39/128-2=-217/128$.
\item \textbf{Consequences.} The individual growth law and the comparison of different windows use II and Section 7. The continuity consequence in K.1 and the wider rates in L are not used to establish either original theorem. The second term of Q is optional.
\end{enumerate}

\clearpage\marksection{S.3}{S.3 Checks at the interfaces}\sect{S.3 \quad Checks at the interfaces}
\sub{Two different moment domains}
The positivity argument in Section 7.1 uses $\delta=1/2$ only for an annular difference. Indeed in the substitution $x=s/b^2$, $z=se^v$ the outer weight is $s^{-1/2-\delta}$. For the original window the absolute moment estimate of Section 6.2 stops strictly below $1/2$. For $\varphi$ the outer integral is over a compact subinterval of $(0,\infty)$, and the double integral is analytic for $\Re\delta>-2$ by the bounds on $K_0$. It is positive at $1/2$ by the square integral in Section 7.1. Consequently, if the product were zero throughout the strip, the entire outer Mellin factor would vanish on a neighborhood of $1/2$ and hence everywhere. This step does not divide by a factor at an unknown zero.

\sub{Uniformity in the telescoping argument}
If $\zeta=1$ on the ball of radius $a>0$ and vanishes beyond $A$, the differences $\zeta(Z/c)-\zeta(Z)$ for $1\le c\le2$ are supported in $a\le\|Z\|\le2A$. Each derivative of order $j$ on the rescaled term has the factor $c^{-j}$. Thus the final partial annulus has the same seminorm bounds, even as $c$ tends to one. For $J>1$ the sum starting at $T\ge1$ satisfies
\[
 \sum_{j\ge0}(1+\log T+j\log 2)^{-J}
 \le (1+\log T)^{-J}
 +\frac{(1+\log T)^{1-J}}{(J-1)\log 2}.
\]
The complete leading terms telescope because substitution in the kernel gives $K_{\zeta_c}(v)=\sqrt c\,K_\zeta(v+\log c)$. The same subtraction cancels on comparing finite and complete integrals. Changing only the group windows leaves the complete integral unchanged.

\sub{Status of the reduction}
The two routes to necessity agree. The direct route isolates the single annular input on which nonconvergence depends. Neither route supplies independent verification of the exterior gap or the uniform local estimates. This audit is a check of implications within the draft. It does not certify the analytic estimates by computation or assert priority.
\clearpage\marksection{U}{U A finite residual test for the exterior}\sect{U \quad A finite residual test for the exterior}
\sub{U.1 \quad Statement in the complex frames of B}
Use the transformed large columns of B, $|q_j|\le d=3\cdot10^{-12}$, and write $S_i=S(p_i,A_i)$. With $0<\varepsilon,\sigma\le u=10^{-10}$ assume for every pair ordered by $|A_i|\le|A_j|$, with $v=A_i/A_j$, $z=A_i(p_j-p_i)$,
\[
 \max\{|vR_i S_i^{-1}S_j U_j|,\ |vR_j S_j^{-1}S_i U_i|\}
 \le\varepsilon(1+|z|^2). \tag{U1}
\]
Assume also that each center has a neighbor at distance at most $\sigma/|A_1|$. Put $\delta=\max(\varepsilon,\sigma)$ and $b_j=A_j/A_1$. Then for one of the two ordered patterns $(\xi_2,\xi_3)$ of B,
\[
 |A_1|\max_{i,j}|p_i-p_j|\le2\sigma,\qquad
 \max_j|q_j|\le6200\delta,\qquad
 \max_{j=2,3}|b_j-\xi_j|\le1.6\cdot10^8\delta .
\]
These deliberately coarse constants refer to the reduced equations. They do not quantify the original gradient threshold. The trace bound improves on the original support only at sufficiently small residual.

\sub{Coarse localization}
At $q_i=q_j=0$ the two left expressions inside the moduli are $f,g$ of B.1. In each of the nine terms, use $|\Delta R|\le200d$, $|\Delta U|\le10d$, $|R|\le50$, $|U|\le2$ entrywise and the entry bound $2(1+|z|^2)$ for each scaled transition. This costs at most $18180d(1+|z|^2)$. Thus the bounds of B.1 hold, and give $|z|<6$, $|v|>1/2$ without passing to a limit. The neighbor graph is connected because it has three vertices and no isolated vertex. Its diameter gives the first conclusion and $|z|\le4\sigma$.

Replace the centers by $p_1$, retaining $q$ and $A$. In either scaled transition matrix the sum of the absolute changes is at most $3|z|+|z|^2$. The entries of $R,U$ are bounded by $1+200d,1+10d$, respectively. Thus both frozen scaled pairings have modulus at most
\[
 \varepsilon(1+16\sigma^2)+(1+200d)(1+10d)(12\sigma+16\sigma^2)
 \le16\delta .
\]
\clearpage\marksection{U.2}{U.2 Reversing a perturbed product}\sect{U.2 \quad Reversing a perturbed product}
At zero trace parameter the frozen pairings give
$|1+v+v^2|\le16\delta+18180d<10^{-6}$. Factoring and using that at least one root distance is at least $\sqrt3/2$ places $v$ within $2\cdot10^{-6}/\sqrt3$ of a primitive root. Since $|v|>1/2$, inversion costs at most two. The two ratios relative to column one must select distinct roots by the third pair test. Thus O applies, and both $|b_j|,|b_j^{-1}|$ are at most $1+4\cdot10^{-6}$.

Take $C,B$ as in O.1, using the actual ratios and traces at the frozen centers. The diagonal of $BC$ is exactly $3i$ by the frame identity. Off diagonal the scaled bound loses at most two on division by $v$. In induced row norm,
\[
 \|BC-3iI\|_\infty\le96\delta,\quad
 \|C\|_\infty,\|B\|_\infty<4,\quad
 \|C^{-1}\|_\infty\le4/(3-96\delta)<2 .
\]
Here $C^{-1}=(BC)^{-1}B$ follows from the convergent inverse series. Since $CB-3iI=C(BC-3iI)C^{-1}$, the entrywise residual in O is at most $768\delta$. Its factor eight gives $6144\delta$. Repeating the zero-parameter comparison at frozen centers with $d$ replaced by $\max|q_j|$ gives
\[
 |1+v+v^2|\le (16+18180\cdot6200)\delta <1.2\cdot10^8\delta .
\]
The same factorization followed by inversion now costs at most $(2/\sqrt3)(1+4\cdot10^{-6})$. This proves U.1.

\sub{Transfer to the phase tests}
Along a hypothetical vanishing sequence of B, the bounded-column case is excluded there. For large columns the frame equations give transformed rows $\lambda R_i/3+o(1)$ with fixed nonzero limiting $\lambda$ after extraction. In each shear the row error after multiplication by $v$ is $o(1)(1+|z|^2)$ by the two displayed matrices in B. Both real projections are tested. Thus (U1) holds with $\varepsilon\to0$ even before comparability. Once comparable, for every fixed $\sigma>0$ an isolated vertex would eventually be eligible for both translations, since $L_i/|A_1|$ is bounded below. The identity $RJU=-3/F$ excludes this by the nonzero modulus of $\lambda a_i s_0^2$. Hence one may take $\sigma\to0$. U.1 forces entry into the inner window, since $\ell/|A_1|$ is bounded. This gives a second derivation of the exterior contradiction with explicit loss at the product reversal.

\clearpage\marksection{Q}{Q A two-term derivation of [4]}\sect{Q \quad A two-term derivation of (4)}
\sub{Local hypotheses and statement}
Use a compact family of sufficiently small patches as in D--G. Assume one holomorphic critical point $v_*$ independent of $\theta$, uniformly invertible complex Hessian there, a uniform gradient gap away from its neighborhood, and $|h'|\ge c>0$ on an interval containing zero and no other angular cusp. The smooth phase has bounded derivatives of the fixed orders used below. The smooth amplitude is supported inside the patch. All norms below are in the integration variables at fixed external parameters.

Use the real coordinates $x$ of G, with $\psi=h(\theta)+x^tJx/2$, $J=\operatorname{diag}(I_{13},-I_{13})$. Let $a(x,\theta)$ include the absolute Jacobian and a smooth cutoff equal to one near the critical point. Define
\[
 a_0(\theta)=a(0,\theta),\quad
 a_1(\theta)=\tfrac i2\sum_{j=1}^{26}J_{jj}\partial_{x_j}^2 a(0,\theta).
\]
Let $\theta(y)$ invert $y=h(\theta)-h(0)$. Put
\[
 B_j(y)=\left|\frac{\sin(3\theta(y))}{y}\right|^{1/2}
 |\theta'(y)|a_j(\theta(y)),\quad j=0,1,
\]
with the smooth value at zero. For the left side $I$ of (4) we obtain
\[
\begin{aligned}
 I={}&-(2\pi)^{13}\sqrt{\pi/2}\, e^{i\lambda h(0)}\lambda^{-29/2}\\
 &\ \times\left[B_0(0)+\lambda^{-1}
 \left(B_1(0)+\tfrac{3i}{2}B_0'(0)\right)\right]
 +O(\lambda^{-33/2}\|A\|_{C^{24}}).
\end{aligned}
\]
This is a local expansion for $\lambda\ge1$. At the critical point the coordinate Jacobian is the reciprocal square root of the absolute real Hessian determinant. By E the real Hessian acts, in complex notation, by conjugating $i\sigma e^{i\theta}\Phi''x$. Multiplication by $i$ pairs opposite eigenvalues. Thus the Gaussian signature phase is one and
\[
 B_0(0)=\frac{\sqrt3\, A(v_*,0)}
 {|h'(0)|^{3/2}|\det_{\C}\Phi''(v_*)|}.
\]
Dropping the correction recovers (4), including its negative sign.

\clearpage\marksection{Q.2}{Q.2 Gaussian calculation and derivative budget}\sect{Q.2 \quad Gaussian calculation and derivative budget}
Use $\widehat a(\xi)=\int e^{-ix\cdot\xi}a(x)\,dx$ at fixed angle. Multiply the quadratic exponential by $e^{-\varepsilon|x|^2/2}$, $\varepsilon>0$. Fourier inversion and the one-dimensional Gaussian integral give, for each sign $\eta=\pm1$, the factor
\[
 (2\pi)^{1/2}(\varepsilon-i\lambda\eta)^{-1/2}
 \exp\{-\xi_j^2/[2(\varepsilon-i\lambda\eta)]\}
\]
with the branch positive on the positive axis. The exponent has nonpositive real part. The thirteen conjugate pairs give prefactor $(2\pi)^{13}(\varepsilon^2+\lambda^2)^{-13/2}$. Dominated convergence against $|\widehat a|$ therefore gives, after removing $(2\pi/\lambda)^{13}$ and the critical exponential,
\[
 (2\pi)^{-26}\int e^{-i\xi^tJ\xi/(2\lambda)}
                      \widehat a(\xi,\theta)\,d\xi .
\]
The constant term gives $a_0$ and the linear term gives $\lambda^{-1}a_1$ by Fourier inversion. The multiplier remainder is bounded by $|\xi|^4/(8\lambda^2)$. Cauchy--Schwarz and Plancherel apply since
\[
 \int_{\R^{26}}|\xi|^8(1+|\xi|^2)^{-18}d\xi<\infty
\]
by the radial exponent $25+8-36=-3$. The same proof applies to four angular derivatives of $a$. The smooth parameter-dependent chart of G therefore uses at most $18+4=22$ amplitude derivatives on this part.

Off the critical neighborhood first remove $e^{i\lambda h}$ and take up to four angular derivatives. Each costs at most one power of $\lambda$. Integrate 19 times in $v$ with the real gradient of $\psi-h$ divided by its squared norm. The normalized power is at most $\lambda^{13+4-19}=\lambda^{-2}$, using at most 23 amplitude derivatives. Compact support removes boundary terms. Consequently the normalized integral in $v$ gives $a_0+\lambda^{-1}a_1+R_\lambda$ with
\[
 \|R_\lambda\|_{C^4_\theta}\lesssim \lambda^{-2}\|A\|_{C^{24}} .
\]
All constants refer to the fixed family above. No angular derivative acts on the cusp in this argument.

\clearpage\marksection{Q.3}{Q.3 The two half-axes and a sign check}\sect{Q.3 \quad The two half-axes and a sign check}
For a compactly supported $C^4$ function $B$ on a fixed interval, consider the transform with positive exponential of $|y|^{1/2}B(y)$. On $y=\pm t$, $t>0$, subtract from $B(\pm t)$ the function
\[
 e^{-t}\{B(0)+(B(0)\pm B'(0))t\}.
\]
The difference vanishes to order two. After multiplication by $t^{1/2}$ its derivatives of orders $j=0,\ldots,4$ are $O(t^{5/2-j}\|B\|_{C^4})$ near zero. A smooth split at $1/\lambda$ and four integrations by parts on the outer piece give $O(\lambda^{-7/2}\|B\|_{C^4})$, since the fourth derivative there integrates to $O(\lambda^{1/2})$ with the same norm.

The subtracted integrals are exactly the sum over both signs of
\[
 \Gamma(3/2)B(0)(1\mp i\lambda)^{-3/2}
 +\Gamma(5/2)(B(0)\pm B'(0))(1\mp i\lambda)^{-5/2}.
\]
Expanding, the order $\lambda^{-5/2}$ terms proportional to $B(0)$ cancel. The leading coefficient is $2\Gamma(3/2)\cos(3\pi/4)=-\sqrt{\pi/2}$ and the derivative coefficient is $2i\Gamma(5/2)\sin(5\pi/4)$, giving ratio $3i/2$. Apply this expansion to $B_0$, its leading term to $B_1$, and the $O(\lambda^{-3/2})$ bound to the transformed remainder in Q.2. Restoring $\lambda^{-13}$ proves Q. The absolute Jacobian handles both orientations. The derivative $B_0'(0)$ retains the orientation of the inverse map.

\sub{Separable test}
The separable example uses the quadratic form above with Gaussian precisions 2 and 1 on its positive and negative subspaces. In the transformed angular variable use $(1+\sigma y)\exp[-y^2/(1-y^2)]/3$ on $|y|<1$, extended by zero. This Schwartz model admits exact Gaussian integration. Relative to its leading term the predicted first correction is $i(-13+3\sigma)/(2\lambda)$. At $\lambda=1024$ the relative error before correction is about $0.004883$ for $\sigma=1$ and $0.007812$ for $\sigma=-1$. The test checks the local signs and powers only. It does not evaluate the original kernel or improve the global remainder in Section 5.
\clearpage\marksection{V}{V Differentiating the normalized remainder}\sect{V \quad Differentiating the normalized remainder}
\sub{An alternative to the commutator in P}
Retain the hypotheses on the charts and packets in P, with the complete real symbol. We rederive the required leading expansion on the central shells $D\le c_0\ell$ and sum the four errors. We use seven horizontal adjoints on these shells. The estimate below concerns the leading term only. The correction in Q is unnecessary.

Write $P_D=DT$, $\lambda=ms$, $h_0=h(0)$ and $B_0$ for the majorant in M. In this appendix $B_0$ does not denote the angular coefficient of Q. For the integral on the left of (4), restrict first to a smooth neighborhood of the critical point, equal to one on a smaller neighborhood. Denote this integral by $I_{\rm near}$. Then
\[
 e^{-i\lambda h_0}\lambda^{29/2} I_{\rm near}
 =-\frac{(2\pi)^{13}\sqrt{3\pi/2}\ A(v_*,0)}
 {|h'(0)|^{3/2}|\det_{\C}\Phi''(v_*)|}+\mathcal R,\qquad
 |P_D^j\mathcal R|\lesssim \lambda^{-1}B_0,\quad 0\le j\le7 .
\]
All derivatives on the left act after removal of the critical exponential. No derivative of that exponential is estimated in absolute value.

\sub{A fixed phase for all these derivatives}
Translate by $v_*$ and use the real quadratic coordinates of G, then use $y=h(\theta)-h_0$. Both changes are smooth in the parameters, including $X/\ell$. The square-root construction of G is valid on finitely many parameter neighborhoods with a common smaller radius by compactness. The angular inverse has bounded derivatives since $|h'|$ stays positive. The factor
\[
 \left|\sin(3\theta(y))/y\right|^{1/2}|\theta'(y)|
\]
extends smoothly by factoring out $y$ in the numerator. Its value at zero is $\sqrt3\,|h'(0)|^{-3/2}$. The new phase after subtraction is $x^tJx/2+y$, independent of the horizontal variables. The cutoffs have support strictly inside the charts, so extensions by zero are smooth. Each scaled derivative of $X/\ell$ costs at most $C D/\ell$. M at $n=0$ and the chain rule therefore bound the transformed smooth amplitude $a$ by
\[
 |\partial_x^\alpha\partial_y^k P_D^j a|\lesssim B_0
 \quad (|\alpha|\le16,\ k\le3,\ j\le7).
\]
This uses at most 26 derivatives of the original smooth amplitude, with the fixed phase charts differentiated as needed. The majorant is independent of $x,y$.

\clearpage\marksection{V.2}{V.2 Two estimates with fixed phase}\sect{V.2 \quad Two estimates with fixed phase}
For any $j\le7$ apply the Gaussian calculation of Q.2 to $P_D^j a$. After removing $(2\pi/\lambda)^{13}$ the result is $P_D^j a(0,y)+E_j(y)$. The elementary inequality $|e^{it}-1|\le |t|$ and Plancherel give
\[
 \|E_j\|_{C^3_y}\lesssim
 \lambda^{-1} B_0
 \left(\int_{\R^{26}}|\xi|^4(1+|\xi|^2)^{-16}\,d\xi\right)^{1/2}
 \lesssim\lambda^{-1}B_0 .
\]
The exponent in the radial tail is $25+4-32=-3$. The compact support in $y$ is uniform.

For a smooth $b$ supported on the fixed interval, the integral of $e^{i\lambda y}|y|^{1/2}b(y)$ is
\[
 -\sqrt{\pi/2}\,\lambda^{-3/2}b(0)
       +O(\lambda^{-5/2}\|b\|_{C^3}).
\]
Indeed on either half-axis subtract $b(0)e^{-t}$, $t=|y|$. The two explicit integrals add to $2\Gamma(3/2)\Re(1-i\lambda)^{-3/2}b(0)$. The residual density has derivatives bounded by $C t^{3/2-k}\|b\|_{C^3}$ near zero for $k\le3$. A smooth split at $1/\lambda$ costs $O(\lambda^{-5/2})$ on the inner part. On the outer part three integrations give $\lambda^{-3}O(\lambda^{1/2})$, including all derivatives of the split. Apply this to both Gaussian terms. At $x=y=0$ the real Morse Jacobian is $|\det_\C\Phi''|^{-1}$. This proves the estimate in V, with the sign shown, for every indicated $j$.

\sub{Complementary patch}
Before any horizontal derivatives, integrate 23 times in the stationary variables on the complement using the gradient gap. The cusp is independent of those variables. The bound is $O(\lambda^{-23} B_0)$ after absolute angular integration. Relative to the leading scale the loss is $m^{-17/2}$, since $s$ stays on a fixed positive annulus. Including the factor $mu^4$ and summing $u\le c_0m$ costs at most $O_J(\W_J(\ell)m^{-7/2})$ per $db/b$. This separate treatment avoids differentiating a parameter-dependent nonstationary exponential.

\clearpage\marksection{V.3}{V.3 Shell errors and a fourth-leg refinement}\sect{V.3 \quad Shell errors and a fourth-leg refinement}
Put $\chi_7=\min(1,u^{-7})$. On the selected patches the critical phase derivative equals the original horizontal derivative at the critical point. Its scaled reciprocal as in M has bounded derivatives by U.3 and the smooth dependence of $v_*$. Seven operations when $u>1$ therefore multiply the bound for $\mathcal R$ by $\chi_7$. For $u\le1$ use the absolute bound. Since evaluation has already taken place, no commutator occurs. With the complementary patch accounted for separately, the bounds in order are
\[
\begin{array}{ll}
 I_{\rm near}\text{ to leading evaluation}&\W_J(\ell)\chi_7 u^4\\
 \text{freezing smooth data}&\W_J(\ell)\chi_7 u^5\\
 \text{fourth packet}&r^{-1}b^{-3}\chi_7u^4\\
 \text{linearizing the phase}&\W_J(\ell)\chi_7 u^6 .
\end{array}
\]
Indeed the common multiplier is $mu^4$. In the second step one interpolation derivative costs $D/\ell$ by P.2, and in the last the phase difference costs $m(D/\ell)^2$ under the interpolated exponential by H.1. Both bounds hold through seven scaled derivatives. The initial and final phases have a common projection gap throughout interpolation by reducing $c_0$ as in P.3.

\sub{Height without a logarithmic weight}
For the third step one can dispense with the extra packet logarithm in P.3. With $\rho=\ell^{-2}$ and $h=\rho t$, the difference in H.1 satisfies
\[
 |P_D^j E_4|\lesssim_j \min(h^3,h)+\rho h|Z_0|,\qquad 0\le j\le7 .
\]
For $j=0$ use H.1 below $1/2$, and boundedness of the exact packet and $G$ above it, where $h\le4\min(h^3,h)$. For positive orders the model term is constant in $Z_0$. At fixed $h$, all positive spatial derivatives of the distance cosine are bounded by a multiple of the cosine itself. The packet derivative bounds in F then give $O_j(h)$ before scaling. If $Z_0$ moves, $D\lesssim |Z_0|$ and $\rho D$ is bounded, so $(\rho D)^j h\lesssim_j \rho h|Z_0|$. This also explains the role of the leg selection.

\clearpage\marksection{V.4}{V.4 Integrated error and reproducible control}\sect{V.4 \quad Integrated error and reproducible control}
The two spatial moment bounds in G and H.1 now reduce the fourth error before normalization to a constant times
\[
 \int_0^\infty
 \left\{\frac{\min(\rho^3t^3,\rho t)}{(1+t^2)^2}
       +\frac{\rho^2t}{(1+t^2)^{3/2}}\right\}dt
 =\frac{\rho^3}{2}\log(1+\rho^{-2})+\rho^2 .
\]
For the first term split at $1/\rho$ and integrate using $1+t^2$ as variable. The rational boundary terms cancel. This is $O(\rho^2)$ for $0<\rho\le1$. Removing the already counted factor $\rho$ gives $m\rho=r^{-1}b^{-3}$. The logarithmic weight used in P.3 is essential only for its coarser cubic bound.

For $p=4,5,6$ the dyadic sums of $\chi_7u^p$ converge at both ends. In the fourth-packet line $b<1$ implies $u\ge b^{-2}$, giving $b^6$ after summation. Hence the remaining $b$ integral, apart from constants and $r^{-1}$, is bounded by
\[
 \int_0^\infty b^{-3}\min(1,b^6)\,db/b=2/3 .
\]
The other three lines cost $O_J(B^{1-J})$ since $\ell\ge r^{23/24}$. The complementary estimate integrates to $O_J(B^{-J-7/2})$. For $u>c_0m$ retain the separate tail argument of P.3 with eight operations, giving $O_J(B^{-J-3})$. Thus the central error remains $O_J(B^{1-J}+r^{-1})$. The seven-operation count applies to the interior comparison only.

\sub{Model check and scope}
For Gaussian precisions $2+x,1+x^2$ on the two subspaces and angular amplitude $(1+xy)e^{-|y|}\sum_{k=0}^4 |y|^k/k!$, the normalized first correction is
$i[13(1+x^2-2-x)+3x]/(2\lambda)$ by Q. Numerical differentiation uses the following procedure. We evaluate the explicit Gaussian and half-axis integrals and differentiate numerically at $x=1/4$ through order seven. Doubling $\lambda$ from 2048 to 4096 reduces the absolute corrected residual at order zero from $1.121\cdot10^{-5}$ to $2.802\cdot10^{-6}$. This noncompact test checks signs and parameter differentiation. It cannot validate the global reduction. In particular the identification of the horizontal transform and removal of its height cutoff in I are separate inputs.
\clearpage\marksection{W}{W A direct plane transform with cancellation}\sect{W \quad A direct plane transform with cancellation}
\sub{W.1 \quad A scalar formula}
This proof bypasses the boundary correlation in I. Write $y,t>0$ for heights, $X\in\R^2$ for the displacement and $\cosh d=(y^2+t^2+|X|^2)/(2yt)$. Put $F_{y,t}(X)=f_w(d)$ and
\[
 g(u)=\int_0^\infty w(p)\frac{\sinh(\pi p)}{\pi p}\cos(pu)\,dp .
\]
This even Schwartz function has integral zero by Fourier inversion, since the spectrum is supported away from zero. For $p>0$,
\[
 \int_\R\frac{e^{ipu}}{\cosh u+\cosh d}\,du
 =\frac{2\pi\sin(pd)}{\sinh d\,\sinh(\pi p)} .
\]
Indeed shift the line up by $2\pi i$ for $d>0$. The top integral in the positive direction is $e^{-2\pi p}$ times the bottom one, the vertical sides vanish, and the residues at $\pm d+i\pi$ sum to $-2i e^{-\pi p}\sin(pd)/\sinh d$. Take the continuous limit at zero by domination. With $a(u)^2=y^2+t^2+2yt\cosh u$ this gives
\[
 F_{y,t}(X)=yt\int_\R g(u)
 \left(\frac1{|X|^2+a(u)^2}-\frac1{|X|^2+a(0)^2}\right)du .
\]
The factor $yt$ includes the half from the spectral formula. Each separate rational kernel fails to be plane integrable. The absolute plane integral of the difference equals
$\pi\log(a(u)^2/a(0)^2)\le\pi |u|$ by radial integration. Thus the subtraction permits absolute interchange for every $y,t$, with an $L^1$ bound proportional to $yt$.

\sub{The transformed difference}
Insert the Laplace representation of both denominators with the same parameter. The difference of the two heat weights has constant sign, so the preceding absolute integral justifies the Gaussian Fourier calculation. At frequency length $k>0$ the transformed difference is
\[
 \pi\int_0^\infty e^{-k^2/(4v)}
       (e^{-a(u)^2v}-e^{-a(0)^2v})\,\frac{dv}{v}
 =2\pi[K_0(ka(u))-K_0(ka(0))].
\]
The constant term now integrates to zero. This argument needs no value of $K_0$ at zero frequency.

\clearpage\marksection{W.2}{W.2 Product formula and a bound at unequal heights}\sect{W.2 \quad Product formula and a bound at unequal heights}
For $x,z>0$ multiply two copies of
$2K_{ip}(x)=\int_\R \exp(-x\cosh v+ipv)\,dv$.
With $u$ the sum of the two integration variables, the real exponent involves
\[
 x\cosh v+z\cosh(u-v)
 =\sqrt{x^2+z^2+2xz\cosh u}\,\cosh(v-v_0),
 \quad \tanh v_0=\frac{z\sinh u}{x+z\cosh u}.
\]
Absolute integration gives
\[
 \int_\R e^{ipu}K_0(\sqrt{x^2+z^2+2xz\cosh u})\,du
 =2K_{ip}(x)K_{ip}(z).
\]
Setting $p=0$ also gives the absolute majorant for inserting the spectrum. Consequently W.1 with $x=ky,z=kt$ gives
\[
 \widehat F_{y,t}(k)=4\pi yt\int_0^\infty
 w(p)\frac{\sinh(\pi p)}{\pi p} K_{ip}(ky)K_{ip}(kt)\,dp
 =ytC(ky,kt),
\]
using the gamma reflection identity. This fixes the plane factor without an inverse transform or an $L^2$ limiting procedure.

\sub{A packet estimate before taking the transform}
For all integers $n,J\ge0$ and every unit direction $e$,
\[
 \|\partial_e^n F_{y,t}\|_1\lesssim_{n,J}
 yt(y+t)^{-n}(1+|\log(t/y)|)^{-J}.
\]
In fact, for $A=\cosh d$, $|\partial_e^j A|/A\lesssim_j(y+t)^{-j}$ for $j\ge1$, by the quadratic numerator. Use the packet bound in F with exponent $J+2$ and integrate with plane area $2\pi yt\sinh d\,dd$ from $|\log(t/y)|$ upwards. Fourier integration by parts in the frequency direction, combined with the order-zero estimate, proves
\[
 |C(x,z)|\lesssim_{n,J}(1+x+z)^{-n}
                         (1+|\log(z/x)|)^{-J}. \tag{W1}
\]
This controls the small-argument region without growth in the ratio of the two heights. It uses smooth spectral averaging, not an estimate on each individual spectral parameter.

\clearpage\marksection{W.4}{W.4 Tail estimate and proof dependencies}\sect{W.4 \quad Tail estimate and proof dependencies}
\sub{A stronger upper tail of the reconstructed model}
After the substitution of R.2 set $x=s/b^2$, $z=se^v$. On the positive $s$ annulus, using boundedness of $G$, the absolute height integral apart from constant factors is bounded by
\[
 r b^{-5}\int_0^\infty z |C(x,z)|^3\,dz
 \lesssim_{n,J} r b^{-5}(1+x)^{-n}(1+|\log x|)^{-J}.
\]
To see this, use $1+|\log x|\le(1+|\log(z/x)|)(1+|\log z|)$ in (W1) and reserve a factor $(1+z)^{-4}$ for integration. The remaining integral with $(1+|\log z|)^J$ is finite at both ends. Thus for $B=1+\log r$,
\[
 \int_{r/B}^\infty r b^{-5}(1+|\log(s/b^2)|)^{-J}\,\frac{db}{b}
 \lesssim_J r^{-4} B^{5-J}
\]
for sufficiently large $r$. Below $r^{-1/24}$ arbitrarily large $n$ give arbitrary inverse powers of $r$. This improves the upper model tail in Section 5. The larger error from the other replacements is unchanged.

\sub{Dependency check}
The plane formula uses the scalar spectrum in Section 1 and the packet estimate in F. The shell-to-product identity uses G, U.3 and the frozen geometry in R.2. Neither step needs the finite part. With the full stationary reduction, the exterior estimates and the direction and density calculations, these steps supply the complete annular term. S.1 then needs one annular difference for necessity. Sufficiency in I still requires the uniform finite-mode bounds of Sections 3--4. The passage to finite cutoffs in II separately uses Section 6.1 or L, followed by the summation in Section 6.2. No converse implication from the cluster set in T is used.

\sub{Numerical control}
A numerical check compares W.1 after transforming the difference with the product formula for a smooth bump on $[1/2,3/2]$. It also tests the scalar identity including $d=0$. Finite quadrature is a normalization check only. The argument above concerns the frozen model and does not independently certify the full sequence of reductions to that model.
\clearpage\marksection{L}{L A wider range of sufficient cutoffs}\sect{L \quad A wider range of sufficient cutoffs}
\sub{Conditional corollary to the local estimates}
Fix $\delta>0$. Under the exterior estimates of Proposition N.1, the resonant chart conditions of Lemma M.1, and the complete annular formula of Section 5 at $L=\infty$, the conclusion of (1) holds for
\[
 Q\ge R^{1/2+\delta},\qquad L\ge 2\log R,\qquad R\ \text{large}.
\]
Constants can depend on $\delta$. The same finite part and subtraction work. We use the complete-limit summation of Section 6.2. We do not assume a uniform bound as $\delta$ tends to zero. The proof avoids taking high angular derivatives of a stationary phase remainder.

\sub{A bound before stationary phase}
Write $S=r^2$, $\ell=rb$, $m=r/b$ on an annulus and work on one resonant patch. For an integer $N>4$, the absolute integrated cost per $db/b$ after horizontal integration by parts, before angular cancellation and before any stationary phase gain, is at most
\[
 C_{N,J}\mathcal W_J(\ell)\ell^{-4}m^{39/2}
 \sum_{D_0}D_0^4(1+D_0/b^2)^{-N}
 \lesssim_{N,J}\mathcal W_J(\ell)r^{31/2}
 \begin{cases}
 b^{2N-47/2},& b<1,\\
 b^{-31/2},& b\ge1 .
 \end{cases} \tag{L1}
\]
Indeed the two factors $\ell^{-2}$ come from the position density and the integrated packet majorant. For $b<1$ sum $b^{2N}D_0^{4-N}$ from $D_0=1$. Otherwise split at $b^2$, giving $O(b^8)$. The same bound applies to each fixed number of angular derivatives of the smooth amplitude, leaving the exponential and angular series outside. In fact the horizontal adjoint acts at fixed angle, so its coefficients acquire only bounded angular derivatives by F. Each of the $N$ horizontal derivatives retains its factor $D_0^{-1}$ by the product estimate in J.1. The smooth compact patch cutoffs are included here.

For the small end $b<r^{-\delta}$ choose $N$ so that $\delta(2N-47/2)>33/2$. Integration of (L1) gives $O_\delta(r^{-1})$. This uses only the absolute summability of the angular coefficients, uniformly for all partial sums and tails. If this region is outside the position chart its contribution is zero.

\clearpage\marksection{L.1}{L.1 Removing the angular and group windows}\sect{L.1 \quad Removing the angular and group windows}
\sub{Missing angular modes at infinite group radius}
For $b\ge r^{-\delta}$ one has $m\le r^{1+\delta}$. If $Q\ge S^{1/2+\delta}$ and $|k|>Q$, then $m/|k|\le r^{-\delta}$. The combined phase is
\[
 |k|\left(6\,\operatorname{sgn}(k)\theta+(m/|k|)s\psi\right).
\]
The derivative of the parenthesis has modulus at least three for sufficiently large $r$ and all its positive-order derivatives are bounded uniformly. Integrate by parts 17 times in $\theta$ after the horizontal operations. The compact angle cutoffs remove boundary terms. The gain summed over missing modes is $O(Q^{-35/2})$ by the coefficient bound in A. Integrating (L1) with the same $N$ gives $O_\delta(r^{31/2})$ before this gain. Thus this region costs $O_\delta(r^{-2})$. On both exteriors use the two separate uniform bounds of C--D. This proves (5) for $L=\infty$ and the wider angular range.

\sub{Group difference at fixed angular truncation}
Compare finite $L$ with infinity on every annulus $1\le S\le R$. The difference of the group factors and all its derivatives vanish unless some $\log(\|g_j\|_F^2/2)\ge L$. Thus $E=\max L_i\gtrsim e^{L/2}$ in C and $\ell\gtrsim e^{L/2}$ in the comparable charts. Derivatives preserve the original majorants since $L\ge1$. In C sum the lowest ball and the geometric $N^{-11/2}$ tail (here $N$ denotes frequency scale). In D sum the two geometric tails there. In each case A.1 gives $O_J((1+L)^{-J})$ by using weight order $J+3$ on the position scales. In the resonant chart $b\gtrsim R/r\ge r$. For large $R$ integrate the second line of (L1) from $cR/r$ to infinity. The result is $O_J((1+L)^{-J}(S/R)^{31/2})$.

At radius one use A.1 directly. Summing the group differences costs at most one logarithm. For the angular comparison alone at $L=\infty$, start at $T=R^{1/100}$, where (3) costs $O(R^{-11/200-\delta/2})$. Sum the corrected annular differences to $R$ as in Section 6.2, using $J>K+2$. This proves the corollary. The argument gives no endpoint at $Q\asymp\sqrt R$ and no necessity for the stated group rate.
\clearpage\marksection{M.3}{M.3 A smaller sufficient horizontal order}\sect{M.3 \quad A smaller sufficient horizontal order}
\sub{Alternative calculation using the stationary estimate}
If the normalized stationary estimate of G is used as well, the small-$b$ part of L admits a shorter derivative budget. This argument is optional. It leaves the rates in L unchanged.

Choose a fixed constant $C>1$ so large that $|s\partial_\theta\psi|\le 3C$ on every patch. Split at $b_0=Cr^{-2\delta}$, with $r$ large enough that $b_0<1$. Above this threshold $m/|k|\le1/C$ for $|k|>Q\ge r^{1+2\delta}$. Thus the combined phase derivative in L.1 still has modulus at least three after division by $|k|$. Use (L1) with $N=12$ here: $2N-47/2=1/2>0$, so the integral before the angular gain is $O(r^{31/2})$. The same 17 angular operations suffice.

Below $b_0$, $m>1$. Apply (M1) with $n=N>4$ first, then G in the stationary variables and Section 3 in angle and radius. The latter proof uses absolute sums over modes after the low and high split, so the gain $m^{-3/2}$ applies to the missing modes alone, regardless of the truncation. No vanishing of $a_*$ is used. Including $m^{-13}$ from stationary phase, the bound per $db/b$ becomes
\[
 \ell^{-4}m^{39/2-13-3/2}
 \sum_{D\ge1\ {\rm dyadic}}D^4(1+D/b^2)^{-N}
 \lesssim_N r b^{2N-9}.
\]
Here $\ell^{-4}m^5=rb^{-9}$. Taking $N\ge 9/2+1/(2\delta)$ makes the integral $O_{\delta,C}(r^{-1})$, since $r b_0^{2N-9}=C^{2N-9}r^{1-2\delta(2N-9)}$. The table counts only horizontal adjoints in the angular tail comparison, taking the larger of the two region orders.
\[
\begin{array}{c|rrrr}
 \delta&1/100&1/20&3/20&1/2\\ \hline
 \text{L, direct sufficient order}&837&177&67&29\\
 \text{M.3, with G}&55&15&12&12
\end{array}
\]
These are sufficient orders for two proofs, not lower bounds. The constants can grow with the order and with $C$. Neither argument covers $\delta=0$.
\clearpage\marksection{J.2}{J.2 Normalization and reproducibility}\sect{J.2 \quad Normalization and reproducibility}
\sub{Pairing and scaling}
After a position change $W'=U_gW$, the original dual variable is $Z=U_g^\dagger Z'$ since $\Re\tr(W^\dagger Z)=\Re\tr((W')^\dagger Z')$. Using $U_g^{-1}$ in place of $U_g^\dagger$ here would generally change an anisotropic window. In the row convention $\det Z^\dagger=\overline{\det Z}$. The symmetric cosine series is real and even, so the angular factor in the local variables is the shifted sine series at $3\theta-\arg\gamma$ up to a period. For real $\gamma$ the two signs of the dual chart give the same absolute cosine cusp. The two families indexed by $\epsilon$ still have different directions.

The scale factors at the stationary configuration can be checked before forming the kernel:
\[
\begin{array}{l|c|c|c}
 \text{source}&m&s&\text{constant}\\ \hline
 \text{dual measure}&18&17&9|D_*|^{-6}\\
 \text{determinant symbol}&3/2&3/2&|\gamma|^{1/2}|D_*|^{-1/2}\\
 \text{stationary directions}&-13&-13&(2\pi)^{13}30375/6\\
 \text{angular cusp}&-3/2&-3/2&-\sqrt{\pi/2}/3\\ \hline
 \text{sum of powers}&5&4&
\end{array}
\]
The cusp row already includes both half-axes. The remaining factors are $(2\pi)^{-9}$ for the inverse transform, two for the fourth packet, and two for the dual signs. The two families are in $M_\varphi$. In the position Jacobian calculation $d^2A_1=|A_1|^2\,db\,d\alpha/b$ at fixed $P$, the two ratio coordinates contribute $|A_1|^4$ at the base, and the two complex horizontal differences give $\ell^{-8}$. These yield the position factor of E. As $S=m\ell$, no further factor of $S$ is attached to the normalized argument of $\varphi$.

\end{document}